\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,longtable}
\usepackage{verbatim}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Vir}{\mathrm{Vir}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\one}{\mathbf1}
\title{Kissing-number bounds for unitary vertex operator algebras,\\
even lattices, and doubly even binary codes}
\author{Gerald H\"ohn\thanks{\raggedright Department of Mathematics, Kansas State University,
Manhattan, KS 66506, USA. Email: \texttt{gerald@monstrous-moonshine.de}.}}
\date{19 December 2026}

\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
We prove that a unitary vertex operator algebra $V$ of central charge
$24$ with $V_1=0$ satisfies $\dim V_2\le196884$. The proof expresses
the defect in this inequality as a sum, with positive coefficients, of
squared norms of components of Casimir vectors. If $\dim V_2>1$,
equality holds if and only if $V_2$ is a conformal $6$-design, and
$V_2$ is then a conformal $11$-design. Equality also determines the
character of $V$ and implies that $V$ is generated by $V_2$ and is its
only irreducible ordinary module. If $V$ is in addition
$C_2$-cofinite, the uniqueness theorem of Dong, Jiang, Jing and Ren identifies
$V$ with the Moonshine module $V^\natural$. The method extends
to first primary vectors of arbitrary weight, and we compare the
resulting bounds with the formal extremal characters up to central
charge $120$. For even lattices and doubly even binary codes whose
rank or length $n\le120$ is divisible by $8$, we determine the optimal
two-point linear-programming bound for the number of minimal vectors
or words when the minimum has the value which is extremal for
self-dual objects. These bounds equal the numbers forced by
self-duality exactly for $n=8$, $16$, $24$ and $48$. We describe the
design conditions in the case of equality, give examples showing the
role of the prescribed minimum, and show that equality for length $48$
characterizes the extremal doubly even self-dual code; the
corresponding statement for lattices of rank $48$ is recalled with a
short proof. Programs verifying all computations in exact arithmetic
are included in the source file.
\end{abstract}

\section{Introduction and the main bound}\label{sec:main}

The kissing number of a lattice is the number of its shortest nonzero
vectors; for a binary linear code the analogous quantity is the number
of words of minimum nonzero weight. A vertex operator algebra (VOA)
has a similar invariant, the space of Virasoro primary vectors of the
smallest positive weight. For a fixed central charge and a fixed value
of this weight one can ask how large this space can be. We call this
the kissing-number problem for VOAs.

Our main result concerns unitary VOAs $V$ of CFT type and central
charge $24$ with $V_1=0$. We prove that $\dim V_2\le196884$. For $\dim V_2>1$,
equality is equivalent to $V_2$ being a conformal $6$-design; it then
is a conformal $11$-design but not a conformal $12$-design. Equality
also forces the character $J=j-744$, generation by $V_2$, and
uniqueness of the irreducible ordinary module. If $V$ is
$C_2$-cofinite, equality characterizes the Moonshine module
$V^\natural$ by \cite[Corollary~15.5]{DJJR}. The proof of the bound
starts from a linear identity between the norms of three Casimir
vectors. Decomposing them into Virasoro highest-weight modules turns
this identity into a sum of squared norms with positive coefficients,
from which both the inequality and the conditions for equality follow.

We study the three kissing-number problems with a prescribed minimum
and without assuming self-duality. For comparison, let $c=n$ be a
positive multiple of eight and put $k=\lfloor n/24\rfloor+1$. For unitary VOAs of CFT type we assume
that the Virasoro-primary spaces $P_h$ vanish for $1\le h<k$ and
bound $\dim P_k$. For even lattices of rank $n$ and minimum $2k$ we
bound the number $N(L)$ of minimal vectors, and for doubly even binary
linear codes of length $n$ and minimum weight $4k$ we bound the number
$A_{4k}$ of minimum words. An extremal self-dual object has these
prescribed minima, and its corresponding multiplicity is determined
by its character, theta series or weight enumerator. Whether that
multiplicity is maximal without self-duality is a separate question.

Table~\ref{tab:intro-comparison} gives four parameters at which the
bounds equal the formal extremal multiplicities in all three settings.
The VOA column counts primary vectors: the dimensions of $V_2$ at
$c=24$ and $V_3$ at $c=48$ are larger by one.
\begin{table}[htbp]
\centering
\begin{tabular}{rrrrr}
\toprule
$c=n$&$k$&VOAs: $\dim P_k$&lattices: $N(L)$&codes: $A_{4k}$\\
\midrule
8&1&248&240&14\\
16&1&496&480&28\\
24&2&196\,883&196\,560&759\\
48&3&42\,987\,519&52\,416\,000&17\,296\\
\bottomrule
\end{tabular}
\caption{Upper bounds with the prescribed minima $k$, $2k$ and $4k$.
All entries are attained, except that attainment of the VOA bound at
$c=48$ is unknown.}
\label{tab:intro-comparison}
\end{table}

For lattices and codes we determine the optimal two-point
linear-programming bounds at the prescribed minima for every multiple
of eight up to $120$. The four rows of
Table~\ref{tab:intro-comparison} are exactly those for which these
bounds equal the formal extremal multiplicities. The other LP bounds
are strictly larger; their optimality within the linear programmes
does not assert attainment by a lattice or code. For VOAs we also
obtain the unconditional bound $\dim P_3\le7\,402\,775$ at $c=56$,
again equal to the formal extremal primary dimension. At
$c=32,40,72,80,96,120$ we obtain the corresponding bounds under the
additional Casimir conditions of Table~\ref{tab:voa}. At $c=64$ an
extremal self-dual VOA is constructed in \cite{Hoehn64}; our bound is
larger than its first primary dimension, and the kissing maximum
remains undetermined.

Equality has different consequences in the three settings. At $c=8$
it characterizes the level-one affine VOA $L_1(E_8)$. At rank $48$
it characterizes the extremal even unimodular lattices, by the results
of Boyvalenkov--Cherkashin \cite[Theorem~5.1]{BC} and Nossek
\cite[Theorem~1.2(1)]{Nossek}; we recall this result with a short
proof. At length $48$ we give a direct proof that equality forces
self-duality, after which the classification in \cite{HLTP}
identifies the code as $QR_{48}$. In these last two cases, equality
first forces a spherical $11$-design and a combinatorial $5$-design,
respectively. In contrast, at $c=n=16$ the examples
$V_{D_{16}}$, $D_{16}$ and $d_{16}$ attain the bounds without being
self-dual.

The agreement with extremal multiplicities is not universal. At
$c=n=32$ and $40$ we exhibit objects with the prescribed minimum and
strictly more minimal elements than the formal extremal multiplicity
in each of the three settings. These examples also show why the
additional VOA hypotheses at these central charges are necessary.
The standard constructions from codes to lattices and from lattices
to VOAs do not in general preserve the prescribed minimum, so they
do not identify the three problems.

The main bound is proved in Section~\ref{sec:mode}.
Section~\ref{sec:equality} treats the case of equality,
Section~\ref{sec:c-dependent} other central charges, and
Section~\ref{sec:weightone} the weight-one space.
Sections~\ref{sec:general-k}--\ref{sec:higher-cases} deal with first
primary vectors of arbitrary weight. Lattices and codes follow in
Sections~\ref{sec:lattice-lp}--\ref{sec:codes}, and
Section~\ref{sec:dictionary} compares the three settings.

\paragraph{Conventions.}

Up to and including Section~\ref{sec:c-dependent}, $V$ denotes a
unitary VOA of CFT type with positive central charge,
finite-dimensional homogeneous spaces and $V_1=0$. We write $Y(u,z)=\sum_{n\in\mathbb Z}u_nz^{-n-1}$. The
positive-definite invariant Hermitian form $H$ of $V$ is normalized by
$H(\one,\one)=1$, and norms are taken with respect to $H$. On the real
form of $V$ fixed by the PCT involution $\phi$, the form $H$ coincides
with the invariant symmetric bilinear form $B(u,v)=H(u,\phi v)$.
We also write $(u,v)$ for $B(u,v)$ on the complex VOA. Thus
$L_n^\dagger=L_{-n}$, and $u_n^\dagger=u_{2-n}$ for a real primary
vector $u$ of weight two. As in \cite{Hoehn}, a rational VOA which is
its only irreducible module is called \emph{self-dual}; such VOAs are
also called holomorphic.

\begin{samepage}
Since $V_1=0$, the Virasoro primary vectors of weight two are the
vectors of $V_2$ orthogonal to $\omega$. Put
\begin{equation}\label{eq:casimir}
 P_2=V_2\cap\omega^\perp,\qquad p=\dim P_2=\dim V_2-1,
 \qquad
 \lambda_n=\sum_{i=1}^{p}(u_i)_{3-n}u_i\in V_n,
\end{equation}
\end{samepage}
where $u_1,\ldots,u_p$ is a real orthonormal basis of $P_2$. The
Casimir vectors $\lambda_n$ do not depend on the choice of this basis.
For $j=2,4,6$ let $w_j$ be the orthogonal projection of $\lambda_j$
onto the space of Virasoro primary vectors of weight $j$.

\begin{theorem}\label{thm:main}
If $c=24$, then
\begin{equation}\label{eq:defect}
 4p=\frac{4p^2}{196883}
       +\frac6{6929}\norm{w_2}^2
       +\frac2{27}\norm{w_4}^2
       +\norm{w_6}^2.
\end{equation}
In particular, $\dim V_2\le196884$.  If $p>0$, equality holds if and
only if $w_2=w_4=w_6=0$.
\end{theorem}

The Moonshine module $V^\natural$ attains the bound.
Corollary~\ref{cor:moonshine} identifies it as the unique
$C_2$-cofinite equality case. The proof of Theorem~\ref{thm:main} uses
the positivity of the invariant form only up to weight six.
Identity~\eqref{eq:defect} refines a known dimension formula: if $p>0$
and $\lambda_6$ is a Virasoro descendant of the vacuum, that is, if
$w_2=w_4=w_6=0$, then $p=196883$ by \cite[Theorem~3.2]{Tuite}; see
also \cite{Matsuo}. Here the components of the Casimir vectors outside
the Virasoro module of the vacuum are kept, and the positivity of
their coefficients in \eqref{eq:defect} gives the inequality without
such an assumption.

\section{A mode identity and its Virasoro decomposition}\label{sec:mode}

The proof of Theorem~\ref{thm:main} has two steps. First, the
commutator formula for modes gives a linear identity between the norms
of $\lambda_2$, $\lambda_4$ and $\lambda_6$. Then each of these norms
is decomposed according to the Virasoro highest-weight modules in which
the components of the vector lie. The coefficients of the resulting
squared norms give the bound.

\begin{lemma}\label{lem:modes}
For every central charge, with the notation of \eqref{eq:casimir},
\begin{equation}\label{eq:normidentity}
 \norm{\lambda_6}^2-3\norm{\lambda_4}^2
       +2\norm{\lambda_2}^2=4p.
\end{equation}
\end{lemma}

\begin{proof}
Put
\[
 K=\sum_{i,j}\norm{(u_i)_1u_j}^2,\qquad
 Q=\sum_{i,j}\bigl(u_i,((u_i)_0u_j)_2u_j\bigr).
\]
Since $(u_i)_{3-n}^\dagger=(u_i)_{n-1}$, we have
\[
 \norm{\lambda_n}^2
 =\sum_{i,j}\bigl(u_i,[(u_i)_{n-1},(u_j)_{3-n}]u_j\bigr)
 +\sum_{i,j}\bigl(u_i,(u_j)_{3-n}(u_i)_{n-1}u_j\bigr).
\]
By the commutator formula,
$[(u_i)_{n-1},(u_j)_{3-n}]
=\sum_{m\ge0}\binom{n-1}{m}((u_i)_mu_j)_{2-m}$,
where $(u_i)_2u_j\in V_1=0$, $(u_i)_3u_j=\delta_{ij}\one$, and
$(u_i)_mu_j=0$ for $m\ge4$. The terms with $m=0$ and $m=3$ contribute
$Q$ and $\binom{n-1}{3}p$ to the first sum. For $m=1$ we use that the
product $a_1b$ on $V_2$ is commutative and that the form is invariant:
with $a=(u_i)_1u_j$ we get $(u_i,a_1u_j)=(u_i,(u_j)_1a)=\norm{a}^2$, so
that this term contributes $(n-1)K$. In the second sum, the vector
$(u_i)_{n-1}u_j$ equals $(u_j)_1u_i$ for $n=2$, equals
$\delta_{ij}\one$ for $n=4$, and vanishes for $n\ge5$; the sum is
therefore $K$, $p$ and $0$, respectively. Hence
\begin{equation}\label{eq:norms}
 \norm{\lambda_2}^2=Q+2K,\qquad
 \norm{\lambda_4}^2=Q+3K+2p,\qquad
 \norm{\lambda_n}^2=Q+(n-1)K+\binom{n-1}{3}p\quad(n\ge5),
\end{equation}
and \eqref{eq:normidentity} follows by taking $n=6$.
\end{proof}

Since the $u_i$ are primary of weight two,
$[L_m,(u_i)_r]=(m+1-r)(u_i)_{m+r}$, and therefore, for $m>0$,
\begin{equation}\label{eq:recurrence}
 L_m\lambda_n=(m+n-2)\lambda_{n-m},
 \qquad \lambda_0=p\one,\quad\lambda_1=0,
\end{equation}
where $\lambda_n=0$ for $n<0$. Skew symmetry gives in addition
\begin{equation}\label{eq:odd}
 \lambda_3=\tfrac12L_{-1}\lambda_2,
 \qquad
 \lambda_5=\tfrac12L_{-1}\lambda_4-\tfrac1{24}L_{-1}^3\lambda_2.
\end{equation}
As a unitary representation of the Virasoro algebra, $V$ is the
orthogonal direct sum of irreducible highest-weight modules. Let $v$ be
a primary vector of weight $h$. By \eqref{eq:recurrence}, the inner
product of $\lambda_n$ with a descendant $L_{-\pi_1}\cdots L_{-\pi_r}v$
of weight $n$ is a multiple of $(\lambda_h,v)$, with a factor depending
only on $n$ and $\pi$. For $h>0$ we have $(\lambda_h,v)=(w_h,v)$, where
$w_h$ denotes the orthogonal projection of $\lambda_h$ onto the space
of primary vectors of weight $h$. Hence the component of $\lambda_n$ in
the sum of all highest-weight modules of weight $h>0$ lies in the
Virasoro module generated by $w_h$. There are no primary vectors of
weight one, and $w_3=w_5=0$, because $\lambda_3$ and $\lambda_5$ lie in
$L_{-1}V$ by \eqref{eq:odd} and are thus orthogonal to all primary
vectors. Consequently $\lambda_2$, $\lambda_4$ and $\lambda_6$ lie in
the sum of the Virasoro modules generated by $\one$, $w_2$, $w_4$ and
$w_6$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $c=24$ and write $a=\norm{w_2}^2$, $b=\norm{w_4}^2$. The projection
calculation described below gives
\begin{align}
 \norm{\lambda_2}^2&=\frac{p^2}{3}+a,
 \notag\\
 \norm{\lambda_4}^2&=\frac{76p^2}{213}+\frac{49a}{41}+b,
 \label{eq:projections}\\
 \norm{\lambda_6}^2&=\frac{238490p^2}{590649}
                    +\frac{10991a}{6929}
                    +\frac{83b}{27}+\norm{w_6}^2.
 \notag
\end{align}
Substituting these expressions into \eqref{eq:normidentity} gives
\eqref{eq:defect}. All coefficients in \eqref{eq:defect} are positive.
Hence $4p\ge4p^2/196883$, that is, $p\le196883$, and for $p>0$ equality
holds if and only if $w_2=w_4=w_6=0$.
\end{proof}

\paragraph{The projection calculation.}
The coefficients in \eqref{eq:projections} depend only on the
commutation relations
\[
 [L_m,L_n]=(m-n)L_{m+n}
       +\frac{c}{12}(m^3-m)\delta_{m+n,0}
\]
of the Virasoro algebra. Let $v_h$ be a highest-weight vector of
weight $h$ and norm one. The vectors $L_{-\pi_1}\cdots L_{-\pi_r}v_h$,
where $\pi=(\pi_1\ge\cdots\ge\pi_r)$ runs through the partitions of
$n-h$ (without parts equal to $1$ if $h=0$), span the subspace of
weight $n$ of the Virasoro module generated by $v_h$; let $G(c,h)$ be
their Gram matrix. For $c=24$ these matrices are positive definite. We
apply this to $v_h=\one$, $w_2/\sqrt a$ and $w_4/\sqrt b$ for
$h=0,2,4$ (if $a=0$ or $b=0$, the corresponding component of
$\lambda_n$ vanishes). By \eqref{eq:recurrence}, the vector of inner
products of $\lambda_n$ with the above vectors is $\alpha q$, where
$\alpha=p,\sqrt a,\sqrt b$, respectively, and where the entry of $q$
belonging to the partition $\pi$ is
\begin{equation}\label{eq:pairing}
 q_\pi=\prod_{j=1}^{r}\Bigl(n-\sum_{i<j}\pi_i+\pi_j-2\Bigr).
\end{equation}
The squared norm of the component of $\lambda_n$ in the module is
therefore $\alpha^2q^{\mathsf T}G(c,h)^{-1}q$. Table~\ref{tab:gram}
lists the partitions, the vectors $q$ and the resulting numbers.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{ccclc}
\toprule
$n$ & $h$ & ordered partitions $\pi$ & $q$ &
$q^{\mathsf T}G(24,h)^{-1}q$\\
\midrule
2&0&$(2)$&$(2)$&$1/3$\\
4&0&$(4),(2,2)$&$(6,8)$&$76/213$\\
4&2&$(2),(1,1)$&$(4,6)$&$49/41$\\
6&0&$(6),(4,2),(3,3),(2,2,2)$&$(10,16,28,48)$&$238490/590649$\\
6&2&$\begin{gathered}(4),(3,1),(2,2),\\[-2pt]
                         (2,1,1),(1,1,1,1)\end{gathered}$
 &$(8,14,24,36,120)$&$10991/6929$\\
6&4&$(2),(1,1)$&$(6,20)$&$83/27$\\
\bottomrule
\end{tabular}
\caption{The six Gram calculations used in \eqref{eq:projections}.}
\label{tab:gram}
\end{table}

For example, $w_2=\lambda_2-(p/6)\omega$, because
$L_2\lambda_2=2p\one$ and $(\omega,\omega)=c/2=12$, and
\[
\begin{split}
 w_4={}&\lambda_4
 -p\left(\frac3{71}L_{-4}+\frac{11}{852}L_{-2}^2\right)\one\\
 &-\left(\frac{11}{82}L_{-2}+\frac9{82}L_{-1}^2\right)w_2.
\end{split}
\]

\section{Equality, conformal designs, and Moonshine uniqueness}
\label{sec:equality}

The squared norms in \eqref{eq:defect} measure the failure of $V_2$ to
be a conformal design. We first characterize equality in
Theorem~\ref{thm:main} in terms of designs, then determine the
character and the ordinary modules of a VOA attaining the bound, and
finally apply the uniqueness theorem for the Moonshine module.

\subsection{Conformal designs at equality}

Let $\pi_{\Vir}$ be the orthogonal projection of $V$ onto
$\Vir(\omega)\one$, the Virasoro module generated by the vacuum, and
let $o(v)=v_{\mathrm{wt}(v)-1}$ be the zero mode of a homogeneous
vector $v$. By definition \cite{Hoehn}, $V_2$ is a \emph{conformal
$t$-design} if $\Tr_{V_2}o(v)=\Tr_{V_2}o(\pi_{\Vir}v)$ for all
homogeneous $v$ of weight at most $t$. The spaces $V_0=\mathbb C\one$
and $V_1=0$ satisfy the corresponding condition for trivial reasons.
Hence, by the criterion \cite[Theorem~2.4]{Hoehn}, $V_2$ is a conformal
$t$-design if and only if $\Tr_{V_2}o(v)=0$ for every primary vector
$v$ of weight $m$ with $1\le m\le t$. For such a vector,
\begin{equation}\label{eq:primarytrace}
 (\lambda_m,v)=(-1)^m\Tr_{V_2}o(v).
\end{equation}
Indeed, invariance and skew symmetry give
$(\lambda_m,v)=\sum_i(u_i,(u_i)_{m-1}v)
=(-1)^m\sum_i(u_i,o(v)u_i)$, where the terms of the skew-symmetry
formula involving $L_{-1}$ do not contribute because $L_1u_i=0$.
Moreover $(\omega,o(v)\omega)=0$. Thus the sum over the basis $(u_i)$
of $P_2$ is the trace of $o(v)$ on all of $V_2$, although $P_2$ need
not be invariant under $o(v)$.

\begin{corollary}\label{cor:design}
Let $V$ be as in Theorem~\ref{thm:main} and suppose that $\dim V_2>1$.
Then the following conditions are equivalent:
\begin{enumerate}
\item[\textup{(i)}] $\dim V_2=196884$;
\item[\textup{(ii)}] $V_2$ is a conformal $6$-design;
\item[\textup{(iii)}] $V_2$ is a conformal $11$-design.
\end{enumerate}
If they hold, then $\lambda_n\in\Vir(\omega)\one$ for all $n\le11$, but
$\lambda_{12}\notin\Vir(\omega)\one$, and $V_2$ is not a conformal
$12$-design. Without the assumption $\dim V_2>1$, each of
\textup{(ii)} and \textup{(iii)} implies $\dim V_2\in\{1,196884\}$.
\end{corollary}

\begin{proof}
Suppose that $V_2$ is a conformal $6$-design. Applying
\eqref{eq:primarytrace} to $v=w_j$ for $j=2,4,6$ gives
$\norm{w_j}^2=(\lambda_j,w_j)=\Tr_{V_2}o(w_j)=0$, and
\eqref{eq:defect} becomes $4p=4p^2/196883$. Hence $p=0$ or
$p=196883$. This proves that \textup{(ii)} implies \textup{(i)}, and
the last assertion; clearly \textup{(iii)} implies \textup{(ii)}.

Conversely, let $\dim V_2=196884$. Then $p=196883$ and
$w_2=w_4=w_6=0$ by Theorem~\ref{thm:main}, and \eqref{eq:projections}
and \eqref{eq:norms} give
\[
 \norm{\lambda_2}^2=\frac{p^2}3,\qquad
 K=\norm{\lambda_4}^2-\norm{\lambda_2}^2-2p
  =\frac{5p^2}{213}-2p=\frac{13859}{3}\,p .
\]
By \eqref{eq:norms}, for $n\ge5$,
\begin{equation}\label{eq:allnorms}
 \norm{\lambda_n}^2
   =\binom{n-1}{3}p+(n-3)K+\norm{\lambda_2}^2 .
\end{equation}
On the other hand, the projection calculation of
Section~\ref{sec:mode}, now with the partitions of $n$ into parts at
least two and the vector $q$ of \eqref{eq:pairing}, gives
\[
 \norm{\pi_{\Vir}\lambda_8}^2
       =\frac{88761}{196883}p^2,
 \qquad
 \norm{\pi_{\Vir}\lambda_{10}}^2
       =\frac{294148}{590649}p^2,
 \qquad
 \norm{\pi_{\Vir}\lambda_{12}}^2
       =\frac{282875933416397}{518707716131049}p^2
\]
(the Gram matrices have the sizes $7$, $12$ and $21$). For $p=196883$
the first two numbers agree with \eqref{eq:allnorms} for $n=8$ and
$n=10$. A vector whose norm equals the norm of its orthogonal
projection lies in the image of the projection; hence
$\lambda_8,\lambda_{10}\in\Vir(\omega)\one$. By skew symmetry, every
$\lambda_n$ with $n$ odd is a linear combination of vectors
$L_{-1}^r\lambda_{n-r}$ with $r\ge1$. Therefore
$\lambda_n\in\Vir(\omega)\one$ for all $n\le11$, and $V_2$ is a
conformal $11$-design by \eqref{eq:primarytrace} and the criterion
quoted above.

For $n=12$ one finds
\[
 \norm{\lambda_{12}}^2-\norm{\pi_{\Vir}\lambda_{12}}^2
 =\frac{20620704}{878199601}\,p>0 .
\]
Since $\lambda_n\in\Vir(\omega)\one$ for $n\le11$, the component of
$\lambda_{12}$ orthogonal to $\Vir(\omega)\one$ is its projection
$w_{12}$ onto the primary vectors of weight $12$. Thus $w_{12}\ne0$ and
$\Tr_{V_2}o(w_{12})=\norm{w_{12}}^2\ne0$, so that $V_2$ is not a
conformal $12$-design.
\end{proof}

\paragraph{Relation to known results.}
The implication from a conformal $6$-design to the value of $\dim V_2$
is known. For a simple VOA of central charge $c$ with $V_1=0$ and
$\dim V_2>1$ which has a positive-definite real form and whose
weight-two space is a conformal $6$-design, the argument of
\cite[Proposition~4.5 and Section~4.6]{Hoehn}, which goes back to
Matsuo \cite{Matsuo}, gives
\[
 \dim V_2=\frac{c(2388+955c+70c^2)}{2(748-55c+c^2)},
\]
provided that $c\ne\frac12,\frac{34}{35},1,\frac12(55\pm\sqrt{33})$.
For $c=24$ this is $\dim V_2=196884$. Moreover, by \cite[Theorem~4.2(i)]{Hoehn}, which in
this case is also due to Matsuo, a simple VOA of central charge
$c\ne\frac12,1$ with a positive-definite real form, $V_1=0$ and
$\dim V_2>1$ whose weight-two space is a conformal $8$-design has
central charge $24$ and $\dim V_2=196884$. What is new in
Theorem~\ref{thm:main} and Corollary~\ref{cor:design} is the
inequality, which requires no design hypothesis, and the fact that
equality implies the design property. That $V^\natural_2$ is not a
conformal $12$-design is noted in \cite[Section~4.8]{Hoehn}.

\paragraph{The case $\dim V_2=1$.}
The condition $\dim V_2>1$ in Corollary~\ref{cor:design} cannot be
omitted: if $V_2=\mathbb C\omega$, then $p=0$, and by
\eqref{eq:primarytrace} the space $V_2$ is a conformal $t$-design for
every $t$. This occurs even for strongly rational VOAs. An example is
\[
 W=\bigl(L(1/2,0)^{\otimes48}\bigr)^{C_{48}},
\]
where the cyclic group $C_{48}$ permutes the tensor factors. It is
unitary of central charge $24$ with $W_1=0$ and
$W_2=\mathbb C(\omega_1+\cdots+\omega_{48})$, and it is strongly
rational by \cite{CarnahanMiyamoto}.

\subsection{The character and the ordinary modules at equality}

In the case of equality, the relation $\lambda_6\in\Vir(\omega)\one$
also controls the characters of $V$ and of its modules: they satisfy a
modular linear differential equation of order three
\cite{Tuite,TuiteVan}. We use it to determine the character of $V$ and
to show, by means of the first two coefficients only, that $V$ has no
irreducible ordinary module other than itself. Neither rationality nor
$C_2$-cofiniteness is needed.

Recall that $L_0$ acts diagonalizably and with finite-dimensional
eigenspaces on an ordinary $V$-module, and that the weights of an
irreducible ordinary module lie in $h+\mathbb Z_{\ge0}$ for a complex
number $h$, its lowest weight. Let $q=e^{2\pi i\tau}$, let
$E_2=1-24q+\cdots$, $E_4=1+240q+\cdots$ and $E_6=1-504q+\cdots$ be the
normalized Eisenstein series, and put
\[
 D_r=q\frac{d}{dq}-\frac r{12}E_2.
\]
All characters are considered as formal series in $q$.

\begin{proposition}\label{prop:ordinary}
Let $V$ be a unitary VOA of CFT type with $c=24$, $V_1=0$ and
$\dim V_2=196884$. Then
\begin{equation}\label{eq:c24-character}
 Z_V(\tau)=\Tr_V q^{L_0-1}=J(\tau)=j(\tau)-744,
\end{equation}
the VOA $V$ is generated by $V_2$, and every irreducible ordinary
$V$-module is isomorphic to $V$.
\end{proposition}

\begin{proof}
A unitary VOA of CFT type is simple: a proper ideal $I$ satisfies
$I_0=0$, so that its orthogonal complement is an ideal containing the
vacuum and therefore equals $V$; hence $I=0$. Since moreover $V_1=0$
and the invariant bilinear form is nondegenerate, $V$ is of strong CFT
type. By Corollary~\ref{cor:design}, $\lambda_6\in\Vir(\omega)\one$;
in the terminology of \cite{TuiteVan}, $V$ is an exceptional VOA of
lowest primary weight two. By \cite[Proposition~4.2]{TuiteVan}, the
character $Z_M=\Tr_Mq^{L_0-1}$ of $M=V$ and of every irreducible
ordinary $V$-module $M$ then satisfies a modular linear differential
equation, which for lowest primary weight two has order three and is
given explicitly in \cite[Theorem~3.3]{Tuite} and
\cite[Section~6]{TuiteVan}. The derivation in \cite{TuiteVan} is based
on Zhu's recursion formula; it uses neither rationality nor
$C_2$-cofiniteness of $V$, nor modular invariance of the characters.
For $c=24$, and in our normalization of the Eisenstein series, the
equation reads
\begin{equation}\label{eq:c24-mlde}
 \left(D_4D_2D_0-\frac{290}{279}E_4D_0
                     +\frac{16}{31}E_6\right)Z=0.
\end{equation}
(The Gram matrices of the Virasoro module of the vacuum which enter
into its derivation are nondegenerate, because this module is
irreducible for $c=24$.)

Inserting $Z=q^x(a_0+a_1q+a_2q^2+\cdots)$ into \eqref{eq:c24-mlde},
one finds that the coefficients of $q^x$ and of $q^{x+1}$ on the
left-hand side are
\begin{equation}\label{eq:c24-indicial}
 P(x)\,a_0,\qquad\text{where}\quad
 P(x)=(x+1)\left(x^2-\frac32x+\frac{16}{31}\right),
\end{equation}
and
\begin{equation}\label{eq:c24-first-recurrence}
 P(x+1)\,a_1+\frac{12}{31}(x+1)(31x-672)\,a_0,
\end{equation}
and that the coefficient of $q^{x+n}$ is $P(x+n)a_n$ plus a linear
combination of $a_0,\ldots,a_{n-1}$. The roots of $P$ are $-1$ and
$x_\pm=(3\pm\sqrt{23/31})/4$.

\emph{The character.}
Since $P(n-1)\ne0$ for all integers $n\ge1$, equation
\eqref{eq:c24-mlde} has at most one solution of the form
$q^{-1}(1+a_1q+a_2q^2+\cdots)$, and $Z_V$ is such a solution. The
function $J$ is a solution of this form as well: the left-hand side of
\eqref{eq:c24-mlde} for $Z=J$ is a weakly holomorphic modular form of
weight $6$ for $\mathrm{SL}_2(\mathbb Z)$ whose coefficients of
$q^{-1}$ and $q^0$ vanish by \eqref{eq:c24-indicial} and
\eqref{eq:c24-first-recurrence} (with $x=-1$ and $a_1=0$); it is
therefore a cusp form of weight $6$, and hence zero. This proves
\eqref{eq:c24-character}.

\emph{Modules.}
Let $M$ be an irreducible ordinary $V$-module of lowest weight $h$,
with character $q^{h-1}(a_0+a_1q+\cdots)$, where $a_n=\dim M_{h+n}$ and
$a_0>0$. Then $x=h-1$ is a root of $P$. Suppose that $x=x_\pm$. Reducing the vanishing of
\eqref{eq:c24-first-recurrence} modulo
$x^2-\frac32x+\frac{16}{31}$ gives
\[
 (403a_1-14268a_0)x=126a_1+16512a_0.
\]
The right-hand side is positive. Hence the coefficient of $x$ is
nonzero, and the equation would make $x$ rational, a contradiction.
Hence $x=-1$, that is, $h=0$, and
\eqref{eq:c24-first-recurrence} gives $P(0)a_1=0$, so that $M_1=0$.

Let $0\ne v\in M_0$. Then $L_{-1}v\in M_1=0$. For $a\in V$ we have
$a_nv=0$ for all sufficiently large $n$, and
$[L_{-1},a_n]=-na_{n-1}$ gives $na_{n-1}v=-L_{-1}a_nv$; by descending
induction, $a_nv=0$ for all $n\ge0$. Thus $v$ is a vacuum-like vector
\cite[Propositions~3.3--3.4]{Li}. The iterate identity gives
$(a_jb)_{-1}v=a_jb_{-1}v$ for all $a,b\in V$ and $j\in\mathbb Z$, so
\[
 V\longrightarrow M,\qquad a\longmapsto a_{-1}v,
\]
is a nonzero homomorphism of $V$-modules. Since $V$ and $M$ are
irreducible, it is an isomorphism.

\emph{Generation.}
Let $W\subseteq V$ be the vertex subalgebra generated by $P_2$. It
contains $\omega$, because $\lambda_2=(p/6)\omega$, and it is invariant
under the PCT involution. Hence $W$ is a unitary VOA of CFT type of
central charge $24$ with $W_1=0$ and $W_2=V_2$. By the part of the
proposition already proved, $Z_W=J=Z_V$, and therefore $W=V$.
\end{proof}

\begin{remark}\label{rem:exceptional}
In the exceptional $c=24$ setting considered here, character
determination and generation by $V_2$ follow from
\cite[Theorems~3.3 and~3.4]{Tuite}; see also
\cite[Proposition~4.4]{TuiteVan}. Equality in our bound supplies the
Casimir condition required by these results. The first-coefficient
calculation gives a direct proof of the ordinary-module assertion.
Alternatively, the rationality of lowest weights in
\cite[Proposition~4.3]{TuiteVan} excludes the two irrational
indicial roots, after which the same vacuum-like-vector argument
applies. For conformal $8$-designs, the character $J$ and self-duality
were obtained in \cite[Theorem~4.2(ii)]{Hoehn} under additional
module hypotheses.
\end{remark}

\subsection{Identification of the equality case}

The Moonshine uniqueness theorems of Dong, Jiang, Jing and Ren
\cite[Theorem~1.1]{DJJR} and A.~Riesen
\cite[Theorem~1.1]{Riesen} state that a strongly rational self-dual
VOA of central charge $24$ with $V_1=0$ is isomorphic to
$V^\natural$. For the present application we use
\cite[Corollary~15.5]{DJJR}: a $C_2$-cofinite VOA of central charge
$24$ with $V_1=0$ which is its only irreducible ordinary module is
isomorphic to $V^\natural$. Proposition~\ref{prop:ordinary} supplies
the hypothesis on the modules at equality.

\begin{corollary}\label{cor:moonshine}
Let $V$ be a $C_2$-cofinite unitary VOA of CFT type of central charge
$24$ with $V_1=0$. Then $\dim V_2\le196884$, with equality if and only if
$V\cong V^\natural$.
\end{corollary}

\begin{proof}
The inequality is Theorem~\ref{thm:main}. If $\dim V_2=196884$, then
$V$ is its only irreducible ordinary module by
Proposition~\ref{prop:ordinary}, and \cite[Corollary~15.5]{DJJR} gives
$V\cong V^\natural$. Conversely, $V^\natural$ is unitary \cite[Theorem~4.15]{DongLin}
and $C_2$-cofinite, and $\dim V^\natural_2=196884$.
\end{proof}

The $C_2$-cofiniteness assumption is used only in this final
identification. The bound, the design characterization of equality,
and Proposition~\ref{prop:ordinary} hold under the unitary hypotheses
alone.

\section{The central-charge-dependent bound}\label{sec:c-dependent}

The calculation of Section~\ref{sec:mode} can be carried out with the
central charge $c$ as a parameter. For $c\ge1$ the Gram matrices
involved are positive definite, and with $p$, $w_2$, $w_4$ and $w_6$
defined as before one obtains
\begin{align}
4p={}&
 \frac{8(c^2-55c+748)}{(2c-1)(5c+22)(7c+68)}p^2
 \notag\\
&+\frac{c(5c^2-572c+11220)}
       {2(c+15)(5c+44)(35c-34)}\norm{w_2}^2
 \label{eq:general}\\
&+\frac{2(40-c)}{9(c+24)}\norm{w_4}^2+\norm{w_6}^2.
 \notag
\end{align}
For $1\le c\le24$ all coefficients on the right-hand side are positive:
the polynomials $c^2-55c+748$ and $5c^2-572c+11220$ are decreasing on
this interval and take the values $4$ and $372$ at $c=24$.

\begin{corollary}\label{cor:general-c}
Let $V$ be a unitary VOA of CFT type with $V_1=0$ and central charge
$1\le c\le24$. Then
\[
 \dim V_2-1\le
 \frac{(5c+22)(2c-1)(7c+68)}{2(c^2-55c+748)}.
\]
If $\dim V_2>1$, equality holds if and only if $w_2=w_4=w_6=0$.
\end{corollary}

The right-hand side equals $155$, $2295$, $96255$ and $196883$ for
$c=8$, $16$, $47/2$ and $24$, respectively. These are the values of
$\dim V_2-1$ for the VOAs $V_L^{+}$ with $L=\sqrt2E_8$ and
$L=BW_{16}$, the Barnes--Wall lattice, for the even part of the Baby
Monster vertex operator superalgebra, and for $V^\natural$; see
\cite{Tuite}. Here $V_L^{+}$ denotes the fixed-point subalgebra of the
lattice VOA $V_L$ under a lift of the isometry $-1$ of $L$. For $p>0$,
the condition
$w_2=w_4=w_6=0$ means that $\lambda_6\in\Vir(\omega)\one$, that is,
that $V$ is an exceptional VOA of lowest primary weight two in the
sense of \cite{Tuite,TuiteVan}. Thus \eqref{eq:general} turns the
dimension formula \cite[Theorem~3.2]{Tuite} for exceptional VOAs into
an inequality for all unitary VOAs with $V_1=0$ and $1\le c\le24$, with
equality exactly for the exceptional ones.

\paragraph{The case $c=8$.}
For $c=8$ the identity \eqref{eq:general} reads
\[
 4p=\frac{4}{155}p^2+\frac{3482}{59409}\|w_2\|^2
 +\frac29\|w_4\|^2+\|w_6\|^2.
\]
Hence $p\le155$, that is, $\dim V_2\le156$. The bound is attained by
$V_{\sqrt2 E_8}^{+}$: its weight-one space vanishes, and
\[
 \dim\bigl(V_{\sqrt2 E_8}^{+}\bigr)_2
 =\binom{9}{2}+\frac{240}{2}=36+120=156,
\]
where the first term counts the vectors $h(-1)h'(-1)\one$ and the
second the vectors $e^{\alpha}+e^{-\alpha}$ for the $120$ pairs
$\pm\alpha$ of vectors of norm $4$ in $\sqrt2E_8$.

The lattice VOA $V_{E_8}=L_1(E_8)$, with character
\[
 \frac{E_4(\tau)}{\eta(\tau)^8}
 =q^{-1/3}\bigl(1+248q+4124q^2+O(q^3)\bigr),
\]
also has central charge $8$, but $\dim(V_{E_8})_1=248$, so that the
bound does not apply to it. For VOAs with $V_1\ne0$ the dimension of
$V_1$ can be bounded instead; this is done in the next section.

\section{A bound for the weight-one space}\label{sec:weightone}

The same Casimir argument gives a bound for the weight-one space.
We now drop the assumption $V_1=0$ and write
\[
 F(c)=\frac{c(5c+22)}{10-c}\qquad(0\le c<10).
\]

\begin{theorem}\label{thm:weightone}
Let $V$ be a unitary VOA of CFT type and central charge $0<c<10$.
Then
\[
 \dim V_1\le F(c).
\]
At $c=8$ this gives $\dim V_1\le248$, with equality if and only if
$V\cong L_1(E_8)$.
\end{theorem}

\begin{proof}
Every weight-one vector is primary, since unitarity gives
$L_1V_1=0$.  Put $p=\dim V_1$, choose a PCT-fixed real orthonormal
basis $u_1,\ldots,u_p$, and set
\[
 \kappa_n=-\sum_i(u_i)_{1-n}u_i,\qquad
 N_n=\|\kappa_n\|^2,\qquad
 a_h=\|\operatorname{pr}_{P_h}\kappa_h\|^2\quad(h=2,4),
\]
where $P_h$ denotes the Virasoro-primary subspace of $V_h$.
The minus sign gives $\kappa_0=p\one$, because
$(u_i)_1u_j=-\delta_{ij}\one$.

The mode commutator gives
\[
 N_2=2p-T,\qquad N_4=3p-T,\qquad
 T=\sum_{i,j}B\bigl(u_i,((u_i)_0u_j)_0u_j\bigr),
\]
and hence $N_4-N_2=p$.  On the other hand, the Ward identity
$L_m\kappa_n=(n-1)\kappa_{n-m}$ and skew symmetry give the
orthogonal projections
\[
 \begin{aligned}
 N_2&=\frac{2p^2}{c}+a_2,\\
 N_4&=\frac{9(c+6)}{c(5c+22)}p^2
       +\frac{9(c+12)}{2(5c+44)}a_2+a_4.
 \end{aligned}
\]
For the weight-four calculation, use the vacuum basis
$(L_{-4}\one,L_{-2}^2\one)$ and the level-two basis above a
weight-two primary.  After factoring out $p$ and $\sqrt{a_2}$,
respectively, their pairing vectors are $(3,3)$ and $(3,6)$.
Their Gram determinants are
$c^2(5c+22)/2$ and $4(5c+44)$, respectively, so these calculations
are valid for every $c>0$, including $c=1$.
Subtracting the two projection formulas yields
\begin{equation}\label{eq:weightone-defect}
 p=\frac{10-c}{c(5c+22)}p^2
       +\frac{20-c}{2(5c+44)}a_2+a_4.
\end{equation}
All three coefficients are positive for $0<c<10$, proving the
bound; the case $p=0$ is immediate.

It remains to identify equality at $c=8$. Unitarity makes $V_1$
reductive \cite[Section~13]{CarpiCodogni}. A PCT-stable Cartan subalgebra
generates a Heisenberg VOA of central charge $\operatorname{rank}V_1$;
positivity of the complementary conformal vector gives
$\operatorname{rank}V_1\le8$.
The classification of simple Lie algebras now shows that
$\dim V_1=248$ forces $V_1\cong E_8$: without an $E_8$ summand,
a reductive Lie algebra of rank at most eight has dimension at most
$136$. The subalgebra generated by $V_1$ is therefore $L_k(E_8)$
at a positive integral level. Its Sugawara central charge satisfies
$c_{\mathrm{aff}}=248k/(k+30)\le8$, forcing $k=1$.

Thus $c_{\mathrm{aff}}=c$, and positivity makes the Sugawara and
original conformal vectors equal.  The positive integral-level
affine VOA $L_1(E_8)$ is rational and has only its vacuum irreducible
module.  Consequently $V$, with the same conformal grading, is a direct
sum of copies of that module.  Each copy contributes a weight-zero
vector, so $V_0=\mathbb C\one$ allows exactly one copy and
$V\cong L_1(E_8)$.  Conversely, $L_1(E_8)$ is unitary and has
$\dim V_1=248$.
\end{proof}

\begin{remark}\label{rem:weightone-equality}
For $p>0$, equality in \eqref{eq:weightone-defect} is equivalent
to $\kappa_4\in\Vir(\omega)\one$. Under this Casimir hypothesis
the dimension formula is \cite[Theorem~2.4]{Tuite}. More generally, for $0<c<10$, equality in
Theorem~\ref{thm:weightone} holds precisely for
$V\cong L_1(\mathfrak g)$ with
\[
 \mathfrak g=A_1,A_2,G_2,D_4,F_4,E_6,E_7,E_8,
 \qquad
 c=1,2,\frac{14}{5},4,\frac{26}{5},6,7,8,
\]
respectively. Indeed, equality in \eqref{eq:weightone-defect} gives
$\kappa_4\in\Vir(\omega)\one$ and
$\kappa_2=(2p/c)\omega$, where $p=\dim V_1>0$.
Let $U$ be the subalgebra generated by $V_1$. By unitarity,
\[
 U\cong M(1)^{\otimes r}\otimes
       \bigotimes_jL_{k_j}(\mathfrak g_j),
 \qquad k_j\in\mathbb Z_{>0},
\]
where $M(1)$ is the rank-one Heisenberg VOA
\cite[Section~13]{CarpiCodogni}. Since $\kappa_2\in U$, also
$\omega\in U$. If $\omega_U$ is the Sugawara vector of $U$, the
coset Virasoro vector $d=\omega-\omega_U$ has zero nonnegative
modes on $U$. As $d\in U$, this gives $d_1d=0$, whereas
$d_1d=2d$, and hence $\omega=\omega_U$. In particular,
\[
 c=r+\sum_j
       \frac{k_j\dim\mathfrak g_j}{k_j+h_j^\vee}
       \in\mathbb Q_{>0}.
\]
Thus the positive-rational-central-charge and integral-level
hypotheses of \cite[Theorem~2.8]{Tuite} are satisfied, and that
theorem gives the asserted list. Conversely, each listed VOA is
unitary and its weight-one dimension is $F(c)$.
\end{remark}

The two sharp $c=8$ bounds concern different prescribed minima.
With $V_1=0$, the VOA $V_{\sqrt2E_8}^{+}$ attains $\dim V_2=156$.
The VOA $L_1(E_8)$ attains $\dim V_1=248$ and has $\dim V_2=4124$.

\section{First primaries of arbitrary weight}\label{sec:general-k}

The argument of Section~\ref{sec:mode} extends to primary vectors of
arbitrary weight. In this section $V$ is a unitary VOA of CFT type with
finite-dimensional homogeneous spaces and central charge $c>1$; the
condition $V_1=0$ is no longer imposed. Let
\[
 P_h=\{v\in V_h: L_mv=0\ \text{for all}\ m>0\}
\]
be the space of primary vectors of weight $h$, and let $k\ge1$ be an
integer such that
\[
 P_h=0\quad\text{for}\ 1\le h<k .
\]
If $P_k\ne0$, we call $k$ the \emph{first primary weight} of $V$. We
write $p=p_k=\dim P_k$. The spaces $V_j$ with $j<k$ consist of
Virasoro descendants of the vacuum, and
\begin{equation}\label{eq:primary-full}
 \dim V_k=p_k+d_{\rm vac}(k),\qquad
 \sum_{j\ge0}d_{\rm vac}(j)q^j=\prod_{r\ge2}(1-q^r)^{-1}
 =1+q^2+q^3+2q^4+2q^5+4q^6+\cdots .
\end{equation}
For example, for $k=3$ the condition on $V$ is $V_1=0$ and
$V_2=\mathbb C\omega$.

Let $u_1,\ldots,u_p$ be an orthonormal basis of the real form of
$P_k$, and put
\begin{equation}\label{eq:general-casimir}
 \kappa_n=(-1)^k\sum_i(u_i)_{2k-1-n}u_i,\qquad
 N_n=\|\kappa_n\|^2,\qquad
 a_h=\|\operatorname{pr}_{P_h}\kappa_h\|^2,
\end{equation}
where $\operatorname{pr}_{P_h}$ denotes the orthogonal projection onto
$P_h$. The sign is chosen such that $\kappa_0=p\one$. For $k=2$ these
are the vectors $\lambda_n$ and the numbers $\norm{w_h}^2$ considered
before. We call the numbers $a_h$ the \emph{defects}. Since
$(u_i)_r^\dagger=(-1)^k(u_i)_{2k-2-r}$ and
$[L_m,(u_i)_r]=((k-1)(m+1)-r)(u_i)_{m+r}$, we obtain as in
Section~\ref{sec:mode}
\begin{align}
 L_m\kappa_n&=((k-1)m+n-k)\kappa_{n-m}\quad(m>0),\label{eq:ward-general}\\
 \kappa_n&=(-1)^n\sum_{r=0}^n\frac{(-1)^r}{r!}
                   L_{-1}^r\kappa_{n-r}.\label{eq:skew-general}
\end{align}
By \eqref{eq:skew-general}, $\kappa_n\in L_{-1}V$ for odd $n$, so that
$\operatorname{pr}_{P_h}\kappa_h=0$ for odd $h$. As before, it follows
that $\kappa_n$ lies in the sum of $\Vir(\omega)\one$ and of the
Virasoro modules generated by the vectors
$\operatorname{pr}_{P_h}\kappa_h$ with $h$ even and $k\le h\le n$. (The
VOA $V$ may contain primary vectors of odd weight; the vectors
$\kappa_n$ have no components in the Virasoro modules generated by
them.)

\subsection{A finite system of identities}

We compute $N_n=\norm{\kappa_n}^2$ in two ways, by the decomposition
into Virasoro modules and by the commutator formula, and then
eliminate the quantities which are not determined by $p$ and the
defects.

\paragraph{Projections.}
For $n\ge h\ge0$ let $G_{n-h}(c,h)$ be the Gram matrix of the vectors
$L_{-m_1}\cdots L_{-m_r}v_h$, where $v_h$ is a highest-weight vector of
weight $h$ and norm one and $(m_1\ge\cdots\ge m_r)$ runs through the
partitions of $n-h$, without parts equal to $1$ if $h=0$. Since $c>1$,
these matrices are positive definite. Let $v_{n,h}$ be the vector with
the entries
\[
 (v_{n,h})_{(m_1,\ldots,m_r)}
   =\prod_{j=1}^r\left((k-1)m_j+n-\sum_{i<j}m_i-k\right),
\]
and put
\[
 Q_{n,h}=Q_{n,h}(c,k)
   =v_{n,h}^{\mathsf T}G_{n-h}(c,h)^{-1}v_{n,h}.
\]
Thus $Q_{h,h}=1$ and $Q_{1,0}=0$; we set $Q_{n,h}=0$ for $n<h$. By
\eqref{eq:ward-general}, the argument of Section~\ref{sec:mode} gives
\begin{equation}\label{eq:general-projection}
 N_n=Q_{n,0}p^2+
       \sum_{\substack{k\le h\le n\\h\ {\rm even}}}Q_{n,h}a_h.
\end{equation}

\paragraph{Modes.}
For $0\le j\le2k-1$ put
\[
 t_j=\sum_{i,\ell}
 B\bigl(u_i,((u_i)_j u_\ell)_{2k-2-j}u_\ell\bigr).
\]
Then, for every even $n>0$,
\begin{equation}\label{eq:mode-general}
 N_n=(-1)^k\sum_{j=0}^{2k-1}
       \left(\binom{n-1}{j}+\delta_{j,n-1}\right)t_j.
\end{equation}
Moreover, for $k\le j\le2k-1$ and $r=2k-1-j$,
\begin{equation}\label{eq:high-t}
 t_j=(-1)^{k+r}Q_{r,0}p.
\end{equation}
Hence $N_n$ is expressed in terms of $p$ and the $k$ unknown numbers
$t_0,\ldots,t_{k-1}$.

\begin{proof}[Proof of \eqref{eq:mode-general} and \eqref{eq:high-t}]
The case $p=0$ is immediate, so suppose that $p>0$.
Since $(u_i)_{2k-1-n}^\dagger=(-1)^k(u_i)_{n-1}$, we have
\[
 N_n=(-1)^k\sum_{i,\ell}
   B\bigl(u_i,(u_i)_{n-1}(u_\ell)_{2k-1-n}u_\ell\bigr).
\]
We write $(u_i)_{n-1}(u_\ell)_{2k-1-n}$ as the sum of the commutator
$\sum_{j\ge0}\binom{n-1}{j}((u_i)_ju_\ell)_{2k-2-j}$ and of
$(u_\ell)_{2k-1-n}(u_i)_{n-1}$. The commutator gives the terms of
\eqref{eq:mode-general} with the binomial coefficients; note that
$(u_i)_ju_\ell=0$ for $j\ge2k$. In the remaining term, the vector
$x=(u_i)_{n-1}u_\ell$ has weight $2k-n$ and vanishes for $n>2k$. By
skew symmetry, $(u_\ell)_{2k-1-n}x-(-1)^nx_{2k-1-n}u_\ell$ lies in
$L_{-1}V$ and is therefore orthogonal to the primary vector $u_i$.
Hence this term contributes $(-1)^{k+n}t_{n-1}$, which for even $n$ is
the term with the Kronecker symbol.

Let now $j\ge k$ and $r=2k-1-j$. The vector $(u_i)_ju_\ell$ has weight
$r<k$ and is therefore a Virasoro descendant of the vacuum. Its inner
products with the vectors $L_{-m_1}\cdots L_{-m_s}\one$ are determined
by the relations $[L_m,(u_i)_j]=((k-1)(m+1)-j)(u_i)_{j+m}$ and
$(u_i)_{2k-1}u_\ell=(-1)^k\delta_{i\ell}\one$. Hence
$(u_i)_ju_\ell=(-1)^k\delta_{i\ell}y_r$ with a vector $y_r$ which does
not depend on $i$ and $\ell$. Summation over $i=\ell$ gives
$\kappa_r=py_r$, so that $\norm{y_r}^2=Q_{r,0}$ by
\eqref{eq:general-projection}. Using skew symmetry and the invariance
of $B$ once more, we find
\[
 t_j=(-1)^k\sum_iB\bigl(u_i,(y_r)_{r-1}u_i\bigr)
    =(-1)^{k+r}B(\kappa_r,y_r)=(-1)^{k+r}Q_{r,0}\,p .
\]
\end{proof}

\paragraph{Elimination.}
By \eqref{eq:mode-general} and \eqref{eq:high-t}, for even $n>0$,
\[
 N_n=\sum_{j=0}^{k-1}\beta_{n,j}t_j+b_n\,p,
\]
where
\[
 \beta_{n,j}=(-1)^k
       \left(\binom{n-1}{j}+\delta_{j,n-1}\right),\qquad
 b_n=\sum_{j=k}^{2k-1}
       \left(\binom{n-1}{j}+\delta_{j,n-1}\right)
       (-1)^{2k-1-j}Q_{2k-1-j,0}.
\]
Use the $k$ equations with $n=2,4,\ldots,2k$ as the base rows for
eliminating $t_0,\ldots,t_{k-1}$.  Their coefficient matrix is
nonsingular for every $k$.  Indeed, after removing the common factor
$(-1)^k$ from each row, row $r$ consists of the first $k$
coefficients of
\[
 (1+z)^{2r-1}+z^{2r-1}
   =(1+2z)f_{r-1}\bigl(z(1+z)\bigr),
\]
where $f_{r-1}$ is monic of degree $r-1$.
To see this, divide by $1+2z$ and use invariance under
$z\mapsto-1-z$.  Monic row elimination replaces these polynomials
by $(1+2z)[z(1+z)]^{r-1}$, whose first $k$ coefficients form a
triangular matrix with diagonal entries $1$.  Thus the determinant
of the original base matrix is $(-1)^k$.

Let $e_n$ be the row of coefficients expressing
$(\beta_{n,0},\ldots,\beta_{n,k-1})$ in these $k$ base rows.
Subtracting that combination gives
\begin{equation}\label{eq:reduced-row}
 R_np=A_np^2+\sum_h B_{n,h}a_h,\qquad n=2k+2,2k+4,\ldots,
\end{equation}
where
\[
 R_n=b_n-e_n b_{\rm base},\qquad
 A_n=Q_{n,0}-e_nQ_{{\rm base},0},\qquad
 B_{n,h}=Q_{n,h}-e_nQ_{{\rm base},h},
\]
and where the index ``base'' refers to the column vector of the
corresponding quantities for $m=2,4,\ldots,2k$. All these numbers are
rational if $c$ is rational.

\paragraph{Certificates.}
Suppose that a linear combination of the identities
\eqref{eq:reduced-row} has the form
\begin{equation}\label{eq:normalized-certificate}
 p=\frac{p^2}{M}+\sum_h\mu_ha_h,\qquad M>0,\quad \mu_h\ge0.
\end{equation}
Since $a_h\ge0$, it follows that $p\le M$ for every unitary VOA of CFT
type with central charge $c$ and $P_h=0$ for $1\le h<k$. We call such
an identity a \emph{certificate} for the bound $p\le M$. If some of
the coefficients $\mu_h$ are negative, the identity still gives
$p\le M$ for those VOAs for which the corresponding defects vanish; we
then speak of a \emph{conditional certificate}.

\subsection{Defects and conformal designs}

For a primary vector $v$ of weight $h>0$ we have, as in
\eqref{eq:primarytrace},
\[
 B(\kappa_h,v)=(-1)^h\Tr_{V_k}o(v).
\]
Here the Virasoro descendants of the vacuum in $V_k$ do not contribute
to the trace, because $o(v)$ maps $\Vir(\omega)\one$ into the Virasoro
module generated by $v$. For the same reason the spaces $V_j$ with
$j<k$ are conformal $t$-designs for all $t$, and the criterion
\cite[Theorem~2.4]{Hoehn} gives
\begin{equation}\label{eq:general-design}
 V_k\text{ a conformal }t\text{-design}
 \quad\Longleftrightarrow\quad
 a_h=0\text{ for all even }k\le h\le t.
\end{equation}
Thus a design hypothesis provides the vanishing of the defects required
in a conditional certificate. Conversely, if $p=M$ in a certificate
\eqref{eq:normalized-certificate}, then $a_h=0$ for all $h$ with
$\mu_h>0$; for a defect whose coefficient is zero, a separate argument
is needed.

\section{Comparison with formal extremal characters}\label{sec:characters}

We now compare the bounds obtained from certificates with the
dimensions occurring for extremal VOAs. In this section $c$ is a
positive multiple of $8$ and $k=\lfloor c/24\rfloor+1$. The character
of a strongly rational self-dual VOA of central charge $c$ is
$\eta^{-c}$ times a modular form of weight $c/2$, that is, a linear
combination of the series $\eta^{-c}E_4^{c/8-3j}\Delta^j$ with
$0\le j\le\lfloor c/24\rfloor$. Such a VOA is called \emph{extremal}
\cite{Hoehn} if $P_h=0$ for $1\le h<k$; its character is then
\begin{equation}\label{eq:ext-char}
 Z_c^{\rm ext}(\tau)=
 \eta(\tau)^{-c}
 \sum_{j=0}^{\lfloor c/24\rfloor}
       A_jE_4(\tau)^{c/8-3j}\Delta(\tau)^j ,
\end{equation}
where the coefficients $A_j$ are determined successively by the
condition that the coefficients of $q^{j-c/24}$ for $0\le j<k$ agree
with those of $q^{-c/24}\prod_{r\ge2}(1-q^r)^{-1}$. The series
$Z_c^{\rm ext}$ is defined whether or not an extremal VOA of central
charge $c$ exists; we call it the \emph{formal extremal character}
and put
\[
 p_k^{\rm ext}=[q^{k-c/24}]Z_c^{\rm ext}-d_{\rm vac}(k).
\]

Table~\ref{tab:voa} lists the numbers $p_k^{\rm ext}$ and indicates in
which cases we prove the bound $p_k\le p_k^{\rm ext}$ for unitary VOAs
of CFT type with $P_h=0$ for $1\le h<k$. The entry U means that the
bound holds for all such VOAs; the entry C$_S$ means that it holds for
those with $a_h=0$ for all $h\in S$; a dash means that no bound equal
to $p_k^{\rm ext}$ is obtained here.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{rrr@{\qquad}rl}
\toprule
$c$&$k$&$p_k^{\rm ext}$&$\dim V_k^{\rm ext}$&
bound $p_k\le p_k^{\rm ext}$\\
\midrule
8&1&248&248&U\\
16&1&496&496&U\\
24&2&196\,883&196\,884&U\\
32&2&139\,503&139\,504&C$_{\{2\}}$\\
40&2&20\,619&20\,620&C$_{\{2\}}$\\
48&3&42\,987\,519&42\,987\,520&U\\
56&3&7\,402\,775&7\,402\,776&U\\
64&3&278\,511&278\,512&---\\
72&4&2\,593\,096\,792&2\,593\,096\,794&C$_{\{6\}}$\\
80&4&173\,492\,850&173\,492\,852&C$_{\{6\}}$\\
88&4&2\,365\,500&2\,365\,502&---\\
96&5&81\,026\,609\,426&81\,026\,609\,428&C$_{\{6\}}$\\
104&5&2\,571\,532\,526&2\,571\,532\,528&---\\
112&5&15\,104\,682&15\,104\,684&---\\
120&6&1\,668\,649\,484\,194&1\,668\,649\,484\,198&C$_{\{6,10\}}$\\
\bottomrule
\end{tabular}
\caption{The numbers $p_k^{\rm ext}$ and
$\dim V_k^{\rm ext}=p_k^{\rm ext}+d_{\rm vac}(k)$ for the formal
extremal characters, and the cases in which the bound
$p_k\le p_k^{\rm ext}$ is proved for unitary VOAs with $P_h=0$ for
$1\le h<k$ (U: without further hypotheses; C$_S$: assuming $a_h=0$ for
$h\in S$).}
\label{tab:voa}
\end{table}

\begin{proposition}\label{prop:voa-table}
Let $c$ be a multiple of $8$ with $8\le c\le120$, let
$k=\lfloor c/24\rfloor+1$, and let $V$ be a unitary VOA of CFT type of
central charge $c$ with $P_h=0$ for $1\le h<k$. If the entry of
Table~\ref{tab:voa} for $c$ is \textup{U}, then
$\dim P_k\le p_k^{\rm ext}$. If the entry is \textup{C}$_S$, then
$\dim P_k\le p_k^{\rm ext}$ provided that $a_h=0$ for all $h\in S$.
\end{proposition}

\begin{proof}
For each of these values of $c$, the linear combination of the
identities \eqref{eq:reduced-row} with the multipliers given in
Table~\ref{tab:voa-certificates} has the form
\eqref{eq:normalized-certificate} with $M=p_k^{\rm ext}$, except that
the coefficients $\mu_h$ with $h\in S$ are negative. These identities
are displayed below, in Section~\ref{sec:higher-cases} and in
Appendix~\ref{app:certificates}. The program described in
Appendix~\ref{app:certificates} recomputes the Gram matrices and the
linear combinations in exact rational arithmetic.
\end{proof}

For $k=1$ the certificates are
\begin{align*}
 c=8:\quad&
 p=\frac{p^2}{248}+\frac1{14}a_2+a_4,\\
 c=16:\quad&
 p=\frac{p^2}{496}+\frac{23}{16306}a_2+12a_6.
\end{align*}
The first one is \eqref{eq:weightone-defect} for $c=8$; the case of
equality is described in Theorem~\ref{thm:weightone}. The second
bound, $\dim V_1\le496$ for $c=16$, is attained by the lattice VOAs of
the two even unimodular lattices of rank $16$ and also by
$V_{D_{16}}=L_1(D_{16})$, which is not self-dual. The defect $a_4$ does
not occur in the second certificate. In fact, if $c=16$ and $p=496$,
then $a_2=a_6=0$, and \eqref{eq:weightone-defect} gives
$a_4=\frac{48}{17}\,p$; thus $V_1$ is a conformal $3$-design but not a
conformal $4$-design.

For $k=2$, identity~\eqref{eq:general}, divided by $4$, gives for
$c=32$ and $c=40$
\begin{align*}
 c=32:\quad&
 p=\frac{p^2}{139503}
       -\frac{982}{1301571}a_2+\frac1{126}a_4+\frac14a_6,\\
 c=40:\quad&
 p=\frac{p^2}{20619}
       -\frac{15}{15026}a_2+\frac14a_6.
\end{align*}
In both cases the coefficient of $a_2$ is negative, and the bound
$p\le p_2^{\rm ext}$ follows only if $a_2=0$. This hypothesis cannot be
omitted. The VOAs $V^\natural\otimes V_{\sqrt2E_8}^{+}$ and
$V^\natural\otimes V_{BW_{16}}^{+}$ are unitary of central charges
$32$ and $40$ with $V_1=0$, and their weight-two spaces have the
dimensions
\[
 196884+156=197040>139504\qquad\text{and}\qquad
 196884+2296=199180>20620,
\]
respectively. They are the analogues of the lattices and codes
considered in Sections~\ref{sec:lattice-examples} and~\ref{sec:codes}.

\paragraph{The design property of extremal VOAs.}
By \cite[Theorem~3.1]{Hoehn}, the homogeneous spaces of an extremal
strongly rational self-dual VOA of central charge $c$ are conformal
$t$-designs with
\[
 t=11,\ 7,\ 3\qquad\text{for }c\equiv0,\ 8,\ 16\pmod{24},
\]
respectively. Hence the hypotheses of all conditional entries of
Table~\ref{tab:voa} are satisfied by extremal VOAs: one has
$S=\{2\}$ for $c=32,40$, $S=\{6\}$ for $c=72,80,96$, and
$S=\{6,10\}$ for $c=120$. Note that $t$ depends only on the residue
class of $c$ modulo $24$ and does not grow with $k$. Design conditions
beyond these are additional hypotheses. If such a hypothesis leads to a
contradiction, this does not exclude the existence of an extremal VOA.

\section{First primary weight at least three}
\label{sec:higher-cases}

We now discuss the cases with $k\ge3$ in more detail. Three situations
occur: a certificate with $M=p_k^{\rm ext}$ (for $c=48$ and $56$), a
certificate with $M>p_k^{\rm ext}$ (for $c=64$), and conditional
certificates with $M=p_k^{\rm ext}$ (for $c=72$, $80$, $96$ and
$120$). The identities \eqref{eq:reduced-row} which are not needed for
a certificate give additional information in the case of equality.

\subsection{Central charges \texorpdfstring{$48$}{48} and \texorpdfstring{$56$}{56}}

For $k=3$ and $c=48$ there is the certificate
\begin{equation}\label{eq:c48}
 p=\frac{p^2}{42987519}
 +\frac{30477040016}{42176392790625}a_6
 +\frac{140215283}{8681924130}a_8
 +\frac{278179336}{2131017741}a_{10}.
\end{equation}
All its coefficients are positive, and we obtain the following
analogue of Theorem~\ref{thm:main}.

\begin{proposition}\label{prop:c48}
Let $V$ be a unitary VOA of CFT type of central charge $48$ with
$V_1=0$ and $V_2=\mathbb C\omega$. Then
\[
 \dim P_3\le42\,987\,519,\qquad\text{that is,}\qquad
 \dim V_3\le42\,987\,520.
\]
If $P_3\ne0$, equality holds if and only if $V_3$ is a conformal
$11$-design.
\end{proposition}

\begin{proof}
The inequality follows from \eqref{eq:c48}. If $V_3$ is a conformal
$11$-design, then $a_6=a_8=a_{10}=0$ by \eqref{eq:general-design}, and
\eqref{eq:c48} gives $p=42\,987\,519$. Conversely, let
$p=42\,987\,519$. Then $a_6=a_8=a_{10}=0$ by \eqref{eq:c48}. The
defect $a_4$ does not occur in \eqref{eq:c48}, but the identity
\eqref{eq:reduced-row} for $n=8$ reads
\[
 \frac{75}{8}p=\frac{25}{114633384}p^2
       -\frac{5341}{2497032}a_4+\frac9{190}a_6+a_8,
\]
and for the given value of $p$ it reduces to $a_4=0$. Hence $V_3$ is a
conformal $11$-design by \eqref{eq:general-design}.
\end{proof}

The bound of Proposition~\ref{prop:c48} is the coefficient of the
formal extremal character
\[
 Z_{48}^{\rm ext}=J^2-393767
 =q^{-2}+1+42\,987\,520q+O(q^2),\qquad J=j-744.
\]
Whether a VOA attaining the bound exists is not known. As for $c=24$,
the space $V_3$ of such a VOA is not a conformal $12$-design; see
Section~\ref{sec:c72-120}.

For $k=3$ and $c=56$ there is the certificate
\[
 p=\frac{p^2}{7402775}
 +\frac{8549443}{343773035100}a_4
 +\frac{182}{3778555}a_6+\frac{112}{759}a_{10},
\]
in which $a_8$ does not occur. If equality holds, then
$a_4=a_6=a_{10}=0$, so that $V_3$ is a conformal $7$-design, and the
unused weight-eight identity is
\[
 \frac{261}{28}p=-\frac{51939}{23685192580}p^2
 -\frac{12997}{3565840}a_4+\frac9{622}a_6+a_8.
\]
At $p=7\,402\,775$ this gives
\[
 a_8=\frac{5416794}{211967}\,p>0 .
\]
Thus $V_3$ is then not a conformal $8$-design, in accordance with the
value $t=7$ for $c\equiv8\pmod{24}$.

\subsection{Central charge \texorpdfstring{$64$}{64}}
For $k=3$ and $c=64$, the linear combination of the identities
\eqref{eq:reduced-row} for $n=8$ and $n=10$ with the multipliers
$-321568/228039$ and $32512/228039$ is
\begin{align}
p={}&\frac{206497}{922782845439}p^2
 +\frac{336284}{40501778751}a_4\notag\\
 &+\frac{3088}{154686455}a_6
 +\frac{32512}{228039}a_{10}.
\label{eq:c64-weaker}\end{align}
The coefficients are positive, and $a_8$ does not occur. Hence every
unitary VOA of CFT type of central charge $64$ with $V_1=0$ and
$V_2=\mathbb C\omega$ satisfies
\[
 \dim P_3\le\left\lfloor\frac{922782845439}{206497}\right\rfloor
 =4468746,\qquad \dim V_3\le4468747.
\]
This bound is much larger than $p_3^{\rm ext}=278511$.
An extremal self-dual VOA with this primary dimension is constructed
in \cite{Hoehn64}. We do not know the maximum of $\dim P_3$ for the
unitary VOAs considered here.

\subsection{Central charges \texorpdfstring{$72$}{72} to
\texorpdfstring{$120$}{120}}\label{sec:c72-120}

For $k=4$ the certificates for $c=72$ and $c=80$ are given in
Appendix~\ref{app:certificates}. For $c=72$ the coefficients of $a_4$,
$a_8$ and $a_{10}$ are positive and the coefficient of $a_6$ is
negative. Hence, if $a_6=0$, then $p\le p_4^{\rm ext}$; for $p>0$, equality
holds if and only if $V_4$ is a conformal $11$-design. For $c=80$ the
defect $a_8$ does not occur; if $a_6=0$ and $p=p_4^{\rm ext}$, we can
only conclude that $a_4=a_{10}=0$, so that $V_4$ is a conformal
$7$-design.

For $k=5$ and $c=96$ we obtain, if $a_6=0$,
\[
 p=\frac{p^2}{81026609426}
  +\frac{121761606}{40446265923805}a_8
  +\frac{429712}{45184302135}a_{10}
  +\frac{32128}{1810225}a_{14}.
\]
The defect $a_{12}$ does not occur. If $p=81\,026\,609\,426$ and
$a_6=a_8=a_{10}=0$, the identity \eqref{eq:reduced-row} for $n=12$
gives
\begin{equation}\label{eq:c96-defect}
 \frac{a_{12}}p=\frac{11014728201250}{133212868309}>0.
\end{equation}
Hence the weight-five space of an extremal VOA of central charge $96$,
which is a conformal $11$-design, cannot be a conformal $12$-design.
More generally, if $k=5$, $c=96$, $p>0$ and $V_5$ is a conformal
$12$-design, then the same identity gives
\[
 p=-\frac{12662730909017482538}{242794387}<0,
\]
which is absurd; no assumption on the modules of $V$ is needed here.
The same phenomenon occurs for $c=24$, $48$ and $72$: for the values
of $p$ for which equality holds (and, for $c=72$, assuming $a_6=0$),
one finds
\[
 \frac{a_{12}}p=\frac{20620704}{878199601},\qquad
 \frac{a_{12}}p=\frac{392718750}{83156711},\qquad
 \frac{a_{12}}p=\frac{13241502840}{242524811},
\]
respectively; for $c=24$ see Corollary~\ref{cor:design}. In each of
these cases $V_k$ is a conformal $11$-design but not a conformal
$12$-design.

This agrees with the analysis of exceptional VOAs in
\cite[Section~6]{TuiteVan}. A VOA with first primary weight $k$ is
exceptional in the sense of \cite{TuiteVan} if
$\kappa_{2k+2}\in\Vir(\omega)\one$. For $k=5$ this condition excludes
the central charge $96$, whereas for $k=6$ the central charge $120$
remains possible. These statements do not decide the existence of
extremal VOAs of central charge $96$ or $120$.

For $k=6$ and $c=120$, the identity \eqref{eq:reduced-row} for $n=14$,
multiplied by $311/17028$, is
\begin{align}
p={}&\frac{p^2}{1668649484194}
-\frac{362577084987}{2731446256201205080}a_6
+\frac{38118337}{9749506412954}a_8\notag\\
&-\frac{134974}{2067876063}a_{10}
+\frac{311}{17028}a_{14}.\label{eq:c120}
\end{align}
Hence $p\le1\,668\,649\,484\,194$ if $a_6=a_{10}=0$. If in addition
equality holds, then $a_8=a_{14}=0$; the defect $a_{12}$ does not occur
in \eqref{eq:c120} and is not determined. Note that the condition
$a_{14}=0$ is weaker than $\kappa_{14}\in\Vir(\omega)\one$, since
$\kappa_{14}$ may have a component in the Virasoro module generated by
$\operatorname{pr}_{P_{12}}\kappa_{12}$.

\subsection{The formal extremal character for \texorpdfstring{$c=120$}{c=120}}

All coefficients of $Z_{120}^{\rm ext}$ are nonnegative. To see this,
write $J=q^{-1}+\sum_{r\ge1}c(r)q^r$ and, for $m\ge1$, let
$J_m=m\,T_mJ=q^{-m}+O(q)$, where $T_m$ denotes the Hecke operator.
Since $c(r)>0$ for all $r\ge1$, we have
\[
 [q^r]J_m=\sum_{a\mid(m,r)}\frac ma\,c(mr/a^2)>0\qquad(r\ge1).
\]
Now $Z_{120}^{\rm ext}$ is a modular function whose terms of
nonpositive degree are those of
$q^{-5}\prod_{r\ge2}(1-q^r)^{-1}$, namely
$q^{-5}+q^{-3}+q^{-2}+2q^{-1}+2$. Hence
\begin{equation}\label{eq:c120-character}
 Z_{120}^{\rm ext}=J_5+J_3+J_2+2J_1+2.
\end{equation}
In particular, the coefficient of $q$ is
\[
 5(333202640600)+3(864299970)+2(21493760)+2(196884)
 =1\,668\,649\,484\,198,
\]
and subtracting $d_{\rm vac}(6)=4$ gives the value of $p_6^{\rm ext}$
in Table~\ref{tab:voa}. The multiplicities of the primary vectors of
each weight, which are the coefficients of
$\bigl(Z_{120}^{\rm ext}-q^{-5}\prod_{r\ge2}(1-q^r)^{-1}\bigr)
\prod_{r\ge1}(1-q^r)$, are not covered by this argument; the program
of Appendix~\ref{app:certificates} verifies that they are nonnegative
up to weight $24$. Of course, none of this shows that a VOA with this
character exists.

\section{Even-lattice kissing bounds with a prescribed minimum}
\label{sec:lattice-lp}

For an even lattice, the inner products of minimal vectors are
integers and therefore take only finitely many values. We use this in
the linear-programming bound for spherical codes.

Let $L$ be an even lattice of rank $n\ge2$, that is, a positive
definite lattice with $(x,x)\in2\mathbb Z$ for all $x\in L$, and let
$2k$ be its minimum. We write $\det L$ for the determinant of a
Gram matrix of $L$. Let $\operatorname{Min}(L)$ be the set of vectors
of norm $2k$ in $L$, and put
\[
 X=\{x/\sqrt{2k}:x\in\operatorname{Min}(L)\}\subset S^{n-1},
 \qquad N=|X|.
\]
If $x,y\in\operatorname{Min}(L)$ and $y\ne\pm x$, then
$(x\pm y,x\pm y)\ge2k$ gives $|(x,y)|\le k$. Since $(x,y)$ is an
integer, the inner products of distinct, non-antipodal points of $X$
lie in the set
\begin{equation}\label{eq:angles}
 {\cal A}_k=\left\{0,\ \pm\frac1{2k},\ldots,\pm\frac{k}{2k}\right\}.
\end{equation}
Thus $X$ is an antipodal spherical code with a finite set of
admissible inner products. Rescaling preserves the spherical code
but changes its relation to the integral lattice. We therefore
prescribe both the rank and the minimum.

Let $Q_j^{(n)}$ be the Gegenbauer polynomial of degree $j$ for the
sphere $S^{n-1}$, normalized by $Q_j^{(n)}(1)=1$; thus
\[
 Q_0=1,\quad Q_1=t,\quad
 Q_{j+1}=\frac{2j+n-2}{j+n-2}tQ_j-\frac{j}{j+n-2}Q_{j-1}
 \quad(j\ge1).
\]
For $n=2$ this recurrence gives the Chebyshev polynomials
$Q_j^{(2)}=T_j$. For every finite subset $X$ of $S^{n-1}$ and every
$j\ge0$ one has
$\sum_{x,y\in X}Q_j^{(n)}((x,y))\ge0$, and $X$ is a spherical
$t$-design if and only if these sums vanish for $1\le j\le t$.

\begin{lemma}\label{lem:lattice-lp}
Let $f=\sum_j f_jQ_j^{(n)}$ be an even polynomial with $f_0>0$,
$f_j\ge0$ for all $j>0$, and $f(t)\le0$ for all $t\in{\cal A}_k$. Then
\begin{equation}\label{eq:lp-bound}
 N\le B(f):=\frac{2f(1)}{f_0}.
\end{equation}
Since $N$ is even, it follows that $N\le2\lfloor B(f)/2\rfloor$. If
$N=B(f)$, then $\sum_{x,y\in X}Q_j^{(n)}((x,y))=0$ for all $j>0$ with
$f_j>0$.
\end{lemma}

\begin{proof}
Since the sums $\sum_{x,y\in X}Q_j^{(n)}((x,y))$ are nonnegative, we
have $N^2f_0\le\sum_{x,y\in X}f((x,y))$. The pairs with $y=\pm x$
contribute $2Nf(1)$ to the right-hand side, and all other terms are
nonpositive. Hence $N^2f_0\le2Nf(1)$. If equality holds, then
$f_j\sum_{x,y}Q_j^{(n)}((x,y))=0$ for all $j>0$.
\end{proof}

We apply the lemma to polynomials vanishing on ${\cal A}_k$,
\begin{equation}\label{eq:lattice-annihilator}
 g_k(t)=t^2\prod_{j=1}^k
             \left(t^2-\frac{j^2}{4k^2}\right),
 \qquad f(t)=g_k(t)h(t^2),
\end{equation}
where $h$ is a polynomial chosen such that the Gegenbauer coefficients
of $f$ are nonnegative and $f_0>0$.

\subsection{Comparison with extremal theta series}

Let now $n\equiv0\pmod8$ and $k=\lfloor n/24\rfloor+1$. An even
unimodular lattice of rank $n$ has minimum at most $2k$; it is called
\emph{extremal} if its minimum is $2k$. The theta series of an
extremal lattice is the unique modular form of weight $n/2$ for
$\mathrm{SL}_2(\mathbb Z)$ of the form
\[
 \Theta_n^{\rm ext}(\tau)=
 1+K_n^{\rm ext}q^k+O(q^{k+1}),\qquad
 q=e^{2\pi i\tau}.
\]
In particular, the number $K_n^{\rm ext}$ of its minimal vectors is
determined by $n$. Table~\ref{tab:lattices} compares $K_n^{\rm ext}$
with the bound of Lemma~\ref{lem:lattice-lp} for the number of minimal
vectors of an arbitrary even lattice of rank $n$ and minimum $2k$.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{rrrrr}
\toprule
$n$&$k$&$\deg f$&bound for $N$&
$K_n^{\rm ext}$\\
\midrule
8&1&4&240&240\\
16&1&6&480&480\\
24&2&6&196\,560&196\,560\\
32&2&10&209\,798&146\,880\\
40&2&10&245\,786&39\,600\\
48&3&10&52\,416\,000&52\,416\,000\\
56&3&14&146\,659\,106&15\,590\,400\\
64&3&14&151\,618\,634&2\,611\,200\\
72&4&14&21\,800\,582\,102&6\,218\,175\,600\\
80&4&18&101\,237\,161\,454&1\,250\,172\,000\\
88&4&18&102\,777\,252\,434&168\,498\,000\\
96&5&18&11\,191\,707\,994\,602&565\,866\,362\,880\\
104&5&18&12\,787\,976\,253\,958&91\,508\,901\,120\\
112&5&22&70\,476\,591\,413\,550&10\,888\,335\,360\\
120&6&20&2\,855\,967\,047\,098\,174&45\,792\,819\,072\,000\\
\bottomrule
\end{tabular}
\caption{Even lattices of rank $n$ and minimum $2k$. The fourth
column is the bound $2\lfloor B_{n,k}/2\rfloor$ for the number $N$ of
minimal vectors, where $B_{n,k}$ is the optimal value of the bound of
Lemma~\ref{lem:lattice-lp} over all admissible polynomials, and
$\deg f$ is the degree of the polynomial used. The last column is the
number of minimal vectors of an extremal even unimodular lattice.}
\label{tab:lattices}
\end{table}

For each row of the table, a polynomial $h$ such that
$f=g_k(t)h(t^2)$ satisfies the hypotheses of
Lemma~\ref{lem:lattice-lp} and $B(f)=B_{n,k}$ is given in
Appendix~\ref{app:lp-optimality} or in the program included in the
source file. The value $B_{n,k}$ is optimal: no polynomial satisfying
the hypotheses of the lemma, of any degree, gives a smaller bound.
This is proved in Appendix~\ref{app:lp-optimality} by exhibiting a
feasible solution of the corresponding primal linear programme with
the same value. The numbers $B_{n,k}$ are rational, but in general
not integral; for example,
\[
 B_{112,5}=
 \frac{351724203211470559982196735779168386509514119168}
 {4990652870079694404799073783327785}.
\]
The bound equals $K_n^{\rm ext}$ exactly for
\begin{equation}\label{eq:lattice-equality-pairs}
 (n,k)=(8,1),\ (16,1),\ (24,2),\ (48,3),
\end{equation}
and is larger for the other rows. We shall see in
Section~\ref{sec:lattice-examples} that for $n=32$, $40$, $56$ and
$64$ there are in fact even lattices of minimum $2k$ with more than
$K_n^{\rm ext}$ minimal vectors.

\subsection{Equality in rank 48}

For rank $48$ the case of equality can be described completely.

\begin{proposition}\label{prop:lattice48}
Let $L$ be an even lattice of rank $48$ and minimum $6$. Then
$|\operatorname{Min}(L)|\le52\,416\,000$, and equality holds if and
only if $L$ is an extremal even unimodular lattice.
\end{proposition}

This result is known. Boyvalenkov and Cherkashin
\cite[Theorem~5.1]{BC} prove the inequality for all antipodal
spherical codes in $S^{47}$ whose inner products between distinct
points lie in $[-1,\frac12]$ and avoid the set
\[
 F=(-1/3,-1/6)\cup(1/6,1/3),
\]
and they show that a code attaining the bound is a spherical
$11$-design. By a result of Nossek \cite[Theorem~1.2(1)]{Nossek}, an
integral lattice of minimum $6$ whose minimal vectors form a spherical
$9$-design is an extremal even unimodular lattice of rank $48$. We
include the short proof; its second part follows
\cite[Lemma~3.3]{Nossek}.

\begin{proof}
For $(n,k)=(48,3)$ we take
\[
 f(t)=t^2\left(t^2-\frac1{36}\right)
          \left(t^2-\frac19\right)
          \left(t^2-\frac14\right)
          \left(t^2+\frac16\right).
\]
Its Gegenbauer coefficients of the degrees $0,2,4,6,8,10$ are
\[
 \left(
 \frac7{242611200},\
 \frac{329}{281428992},\
 \frac{191149}{2345241600},\
 \frac{43418459}{1504189440},\
 \frac{82110833}{288645120},\
 \frac{3260719}{7364608}
 \right).
\]
They are positive, and $f(1)=245/324$. Hence
$N\le B(f)=52\,416\,000$ by Lemma~\ref{lem:lattice-lp}.

Suppose that equality holds. Then the sums
$\sum_{x,y\in X}Q_j^{(48)}((x,y))$ vanish for $j=2,4,\ldots,10$ by
Lemma~\ref{lem:lattice-lp}, and for all odd $j$ because $X=-X$. Hence
$X$ is a spherical $11$-design. Assume that $L\ne L^*$, let $v$ be a
vector of minimal norm in a nonzero class of $L^*/L$, and put
$r=(v,v)>0$. For $x\in\operatorname{Min}(L)$ the number $(x,v)$ is an
integer, and $(v\pm x,v\pm x)\ge r$ gives $|(x,v)|\le3$. Since the
averages of $(x,v)^{2i}$ over $\operatorname{Min}(L)$ are determined
by the design property for $i\le4$, we obtain
\begin{align*}
 0&=\frac1{|\operatorname{Min}(L)|}
 \sum_{x\in\operatorname{Min}(L)}
 (x,v)^2\big((x,v)^2-1\big)\big((x,v)^2-4\big)\big((x,v)^2-9\big)\\
 &=\frac{3r}{5200}
   \big(35r^3-630r^2+3822r-7800\big).
\end{align*}
Now $r$ is a positive rational number. The reciprocal polynomial
\[
 -7800r^3+3822r^2-630r+35
\]
is Eisenstein at $7$, so the cubic has no rational root. This
contradiction shows that $L=L^*$. Thus $L$ is an
even unimodular lattice of rank $48$ and minimum $6$, that is, an
extremal lattice. Conversely, an extremal even unimodular lattice of
rank $48$ has $K_{48}^{\rm ext}=52\,416\,000$ minimal vectors.
\end{proof}

Four extremal even unimodular lattices of rank $48$ are known, denoted
by $P_{48p}$, $P_{48q}$, $P_{48n}$ and $P_{48m}$; see \cite{NebeMod}.
Boyvalenkov and Cherkashin also show that a spherical $11$-design in
$S^{47}$ without inner products in $F$, or without inner products in
$F'=(-\frac12,-\frac13)\cup(\frac13,\frac12)$, has at least
$52\,416\,000$ points \cite[Theorems~6.1 and~6.2]{BC}.

\section{Unimodularity and spherical designs}
\label{sec:lattice-examples}

\subsection{Equality and unimodularity}

For each of the four pairs \eqref{eq:lattice-equality-pairs} the bound
is attained by extremal even unimodular lattices: by $E_8$, by
$E_8\perp E_8$ and $D_{16}^{+}$, by the Leech lattice $\Lambda_{24}$,
and by the lattices of rank $48$ just mentioned.

For rank $16$, however, equality does not imply unimodularity: the
root lattice $D_{16}$ satisfies
\[
 \det D_{16}=4,\qquad \min D_{16}=2,\qquad
 |\operatorname{Min}(D_{16})|=2\cdot16\cdot15=480.
\]
This is reflected in the polynomial $f=g_1(t)(8t^2-3)$ used for
$n=16$, whose Gegenbauer coefficient of degree $4$ is zero. In the
case of equality the minimal vectors form a spherical $3$-design, and
the sums of Lemma~\ref{lem:lattice-lp} vanish also for $j=6$, but the
minimal vectors need not form a spherical $4$-design. In fact, the
root systems of $D_{16}$ and of $E_8\perp E_8$ are not spherical
$4$-designs. On the normalized roots of $D_{16}$, the average of
$x_1^4$ is $1/32$, whereas its average on $S^{15}$ is $1/96$.
For $E_8\perp E_8$, the fourth power of the norm of projection onto
one summand averages to $1/2$ on the normalized roots and to $5/18$
on $S^{15}$.

For some ranks, $K_n^{\rm ext}$ is not an upper bound for the number
of minimal vectors of all even lattices of rank $n$ and minimum $2k$.
For example,
\begin{align*}
 \Lambda_{24}\perp\sqrt2E_8:\quad&
 n=32,\quad\min=4,\quad N=196\,800>146\,880,\\
 \Lambda_{24}\perp BW_{16}:\quad&
 n=40,\quad\min=4,\quad N=200\,880>39\,600.
\end{align*}
Here $BW_{16}$ is the Barnes--Wall lattice, which has minimum $4$,
determinant $2^8$ and $4320$ minimal vectors; note that the minimal
vectors of an orthogonal sum of two lattices with the same minimum
are those of the two summands. Similarly, if $P_{48}$ is an extremal
even unimodular lattice of rank $48$, then $P_{48}\perp\sqrt3E_8$ and
$P_{48}\perp\sqrt3(E_8\perp E_8)$ are even lattices of minimum $6$ and
ranks $56$ and $64$ with $52\,416\,240$ and $52\,416\,480$ minimal
vectors, whereas $K_{56}^{\rm ext}=15\,590\,400$ and
$K_{64}^{\rm ext}=2\,611\,200$.

\subsection{Extremal lattice constructions}

Table~\ref{tab:existence} summarizes what is known about the existence
of extremal even unimodular lattices, according to the sources
consulted on 18 November 2026. The known lattices up to rank $80$ are
described in \cite[Section~2.3]{NebeMod}.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{rlp{99mm}}
\toprule
rank&minimum&extremal even unimodular lattices\\
\midrule
8&2&$E_8$, unique.\\
16&2&$E_8\perp E_8$ and $D_{16}^{+}$.\\
24&4&The Leech lattice, unique.\\
32, 40&4&Examples are known.\\
48&6&At least four examples are known.\\
56, 64&6&Examples are known.\\
72&8&Examples are known, among them Nebe's lattice $\Gamma_{72}$.\\
80&8&Examples are known.\\
88&8&Constructions are announced in a 2026 preprint of Sakamoto
\cite{Sakamoto88}; the minima were determined by computer and have not
been verified here.\\
96, 104&10&No example was found in the sources consulted.\\
112&10&A construction is claimed in an unrefereed computational
repository \cite{Claim112}; it has not been verified here.\\
120&12&No example was found in the sources consulted.\\
\bottomrule
\end{tabular}
\caption{Known extremal even unimodular lattices.}
\label{tab:existence}
\end{table}

In the catalogue \cite{NebeSloane} the minima of the lattices of rank
$88$ and $112$ are marked as claimed by their authors, which is why
these two rows are qualified. The paper \cite{Kominers26} studies,
under hypotheses, the Siegel theta series of degree two of extremal
lattices of the ranks $48$, $72$, $96$ and $120$; it does not address
their existence.

\subsection{Stronger design conditions}

Design conditions on the set of minimal vectors which go beyond those
implied by equality in the linear-programming bound are very
restrictive. We consider lattices of rank at least two. By results of
Martinet and Nossek \cite[Theorems~1.2 and~2.1]{Nossek}, an even
lattice of minimum $6$ whose minimal vectors form a spherical
$9$-design is an extremal even unimodular lattice of rank $48$, and
there is no even lattice of minimum at most $10$ whose minimal vectors
form a spherical $13$-design. The minimal vectors of the Leech lattice
and of the extremal even unimodular lattices of rank $48$ and $72$
form spherical $11$-designs. The Barnes--Wall lattice $BW_{16}$ is an
example of an even lattice of minimum $4$ which is not unimodular and
whose minimal vectors form a spherical $7$-design.

Design strength concerns the normalized shell, whereas unimodularity
also depends on scale. Thus the $11$-design classification in
\cite[Theorem~1.2(2)]{Nossek} requires care when interpreted as an
isometry statement for arithmetic rescalings. For example,
\[
 \sqrt2\,\Lambda_{24}\text{ is even},\qquad
 \min(\sqrt2\,\Lambda_{24})=8,\qquad
 \det(\sqrt2\,\Lambda_{24})=2^{24},
\]
and the normalized minimum shell remains a spherical $11$-design.
Consequently an $11$-design shell with minimum at most $8$ need
not be unimodular. We use no complete $11$-design classification
without a fixed normalization; the rank-$48$, minimum-$6$ result
used above is unaffected.

By a theorem of Venkov \cite[Chapter~7, Theorem~23]{ConwaySloane},
every nonempty layer of an extremal even unimodular lattice of rank
$n$ is a spherical $t$-design with $t=11$, $7$, $3$ for
$n\equiv0$, $8$, $16\pmod{24}$, respectively. As for VOAs, $t$ depends
only on the residue class of $n$ modulo $24$. For example, the minimal
vectors of an extremal lattice of rank $96$ would form a spherical
$11$-design. Since they need not form a $13$-design, the nonexistence
result quoted above does not exclude such a lattice. For rank $120$
the minimum is $12$, which is outside the range of that result.

\section{Doubly even binary codes at a prescribed minimum weight}
\label{sec:codes}

\subsection{Minimum words and their intersections}

For binary codes, the role of the inner products is played by the
sizes of the intersections of supports. Let
$C\subseteq\mathbb F_2^n$ be a nonzero binary linear code which is
\emph{doubly even}, that is, all of whose words have weight divisible
by four; we do not assume that $C$ is self-dual. Let
\[
 d=\min\{\operatorname{wt}(u):0\ne u\in C\}=4k,\qquad
 {\cal B}=\{\operatorname{supp}(u):\operatorname{wt}(u)=d\},\qquad
 A_d=|{\cal B}|.
\]
Thus $A_d$ is the number of words of minimum weight. We call the
elements of ${\cal B}$ \emph{blocks}. As for lattices, both $n$ and
$d$ are prescribed.

Since
\[
 \operatorname{wt}(u+v)
 =\operatorname{wt}(u)+\operatorname{wt}(v)
       -2|\operatorname{supp}(u)\cap\operatorname{supp}(v)|,
\]
and all weights are divisible by four, the supports of any two words
of $C$ intersect in an even number of coordinates; in particular, $C$
is self-orthogonal. If $B$ and $D$ are distinct blocks, the sum of the
corresponding words has weight at least $4k$. Hence
\begin{equation}\label{eq:code-overlaps}
 |B\cap D|\in\{0,2,\ldots,2k\},\qquad
 |B\cap D|\ge\max(0,8k-n).
\end{equation}
In all cases considered below we have $d\le n/2$, so that the second
condition is empty. In contrast to the lattice case, there is no
antipodal symmetry.

Since a set of $2k+1$ coordinates is contained in at most one block,
we have the elementary bound
\begin{equation}\label{eq:code-packing}
 A_{4k}\le
 \frac{\binom{n}{2k+1}}{\binom{4k}{2k+1}}.
\end{equation}
Equality holds for the extended Hamming code $H_8$ and for the
extended Golay code $G_{24}$, whose words of minimum weight form the
Steiner systems $S(3,4,8)$ and $S(5,8,24)$. The bound of the next
subsection also uses the fact that the intersections are even, and is
stronger in general.

\subsection{The Johnson-scheme bound}

Let $d=4k\le n/2$. The $d$-subsets of a set of $n$ elements form the
Johnson scheme $J(n,d)$. For $0\le i\le d$ let $Q_i(s)$ be the value
of its $i$-th zonal spherical function on pairs of $d$-sets
intersecting in $s$ elements, normalized by $Q_i(d)=1$; an explicit
formula is given in Appendix~\ref{app:code-lp}. These functions take
the place of the Gegenbauer polynomials. Since the primitive
idempotents of the scheme are positive semidefinite \cite{Delsarte},
we have
\[
 \sum_{B,D\in{\cal B}}Q_i(|B\cap D|)\ge0
\]
for every family ${\cal B}$ of $d$-subsets, and ${\cal B}$ is a
$t$-design if and only if these sums vanish for $1\le i\le t$.

\begin{lemma}\label{lem:code-lp}
Let
\[
 F(s)=1+\sum_{i=1}^d b_iQ_i(s),\qquad
 b_i\ge0,\qquad
 F(s)\le0\quad(s=0,2,\ldots,d/2).
\]
Then $A_d\le F(d)=1+\sum_i b_i$, and hence
$A_d\le\lfloor F(d)\rfloor$. If $A_d=F(d)$, then
$\sum_{B,D\in{\cal B}}Q_i(|B\cap D|)=0$ for all $i$ with $b_i>0$.
\end{lemma}

\begin{proof}
Put $N=A_d$. Since the sums $\sum_{B,D}Q_i(|B\cap D|)$ are
nonnegative, we have $N^2\le\sum_{B,D}F(|B\cap D|)$. The pairs with
$B=D$ contribute $NF(d)$ to the right-hand side, and all other terms
are nonpositive by \eqref{eq:code-overlaps}. Hence $N^2\le NF(d)$, and
in the case of equality $b_i\sum_{B,D}Q_i(|B\cap D|)=0$ for all $i$.
\end{proof}

Let $B_{n,d}$ denote the minimum of $F(d)$ over all functions $F$
satisfying the hypotheses of Lemma~\ref{lem:code-lp}. For the
parameters considered below, Appendix~\ref{app:code-lp} and the
program in the source file give such a function $F$ together with a
feasible solution of the corresponding primal linear programme with
the same value, which proves that $F(d)=B_{n,d}$. The number
$B_{n,d}$ is the best bound which can be obtained from the conditions
\eqref{eq:code-overlaps} on pairs of blocks alone. Further properties
of linear codes are not used, and for actual codes better bounds may
hold.

\subsection{Comparison with extremal Type II codes}

A doubly even self-dual binary code is called a code of
\emph{Type~II}. The length $n$ of such a code is divisible by $8$, and
its minimum weight is at most
\[
 d_{\rm ext}=4\lfloor n/24\rfloor+4,
\]
see \cite{MallowsSloane}; the code is called \emph{extremal} if its
minimum weight is $d_{\rm ext}$. Let $\ell=n/8$,
$m=\lfloor n/24\rfloor$ and $k=m+1$. By Gleason's theorem, the weight
enumerator of a Type~II code is a polynomial in $\phi_8$ and
$\phi_{24}$, where
\[
 \phi_8=x^8+14x^4y^4+y^8,\qquad
 \phi_{24}=x^4y^4(x^4-y^4)^4 .
\]
The weight enumerator of an extremal code is therefore
\begin{equation}\label{eq:gleason}
 W_n^{\rm ext}(x,y)
   =\sum_{j=0}^{m}\gamma_j\phi_8(x,y)^{\ell-3j}\phi_{24}(x,y)^j,
\end{equation}
where $\gamma_0=1$ and $\gamma_1,\ldots,\gamma_m$ are determined by
the condition that the coefficients of $x^{n-4i}y^{4i}$ vanish for
$1\le i\le m$; see \cite{ElkiesKominers}. We call $W_n^{\rm ext}$ the
\emph{formal extremal weight enumerator} and denote by
$A_{4k}^{\rm ext}$ its coefficient of $x^{n-4k}y^{4k}$.
Table~\ref{tab:codes} compares $A_{4k}^{\rm ext}$ with the bound of
Lemma~\ref{lem:code-lp} for doubly even codes of length $n$ and
minimum weight $4k$.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{rrrrrl}
\toprule
$n$&$k$&$d=4k$&$\lfloor B_{n,d}\rfloor$&$A_d^{\rm ext}$
 &extremal Type~II code\\
\midrule
8&1&4&14&14&known\\
16&1&4&28&28&known\\
24&2&8&759&759&known\\
32&2&8&773&620&known\\
40&2&8&978&285&known\\
48&3&12&17\,296&17\,296&known\\
56&3&12&19\,670&8\,190&known\\
64&3&12&40\,443&2\,976&known\\
72&4&16&455\,632&249\,849&open\\
80&4&16&626\,677&97\,565&known\\
88&4&16&748\,988&32\,164&known\\
96&5&20&6\,229\,615&3\,217\,056&open\\
104&5&20&8\,441\,776&1\,138\,150&known\\
112&5&20&30\,184\,722&355\,740&known\\
120&6&24&206\,693\,626&39\,703\,755&open\\
\bottomrule
\end{tabular}
\caption{Doubly even codes of length $n$ and minimum weight $d=4k$.
The fourth column is the bound $\lfloor B_{n,d}\rfloor$ for the number
of words of weight $d$, and the fifth column is the corresponding
coefficient of the formal extremal weight enumerator. The last column
indicates whether an extremal Type~II code of length $n$ is known,
according to the sources consulted on 18 November 2026.}
\label{tab:codes}
\end{table}

In Table~\ref{tab:codes} the bound equals $A_d^{\rm ext}$ exactly for
\begin{equation}\label{eq:code-equality-pairs}
 (n,k)=(8,1),\ (16,1),\ (24,2),\ (48,3).
\end{equation}
These are the four pairs \eqref{eq:lattice-equality-pairs} found for
lattices.

All coefficients of the fifteen polynomials $W_n^{\rm ext}$ of
Table~\ref{tab:codes} are nonnegative integers; in particular, this
holds for $n=120$. For $n=24m$ one has
\[
 A_{4m+4}^{\rm ext}
 =\frac{\binom{24m}{5}}{\binom{4m+4}{5}}
      \binom{5m-2}{m-1}.
\]

\paragraph{Known extremal codes.}
For the four pairs \eqref{eq:code-equality-pairs}, extremal Type~II
codes are the extended Hamming code $H_8$, the two Type~II codes of
length $16$, the extended Golay code $G_{24}$, and the extended
quadratic residue code $QR_{48}$, which is the only extremal Type~II
code of length $48$ \cite{HLTP}. Extremal Type~II codes are known for
all lengths $n\le120$ which are divisible by $8$ and not by $24$. For
example, a code of length $112$ was constructed in \cite{Harada112},
and further ones in \cite{Harada20}; compare the situation for
lattices of rank $112$ in Table~\ref{tab:existence}. For
the lengths $72$, $96$ and $120$ the existence of extremal codes is
open; see \cite{GulliverHarada,Harada112,HaradaDesign26}. The codes of
length $120$ constructed in \cite{Harada20} have minimum weight $20$.

\subsection{Different minima at the same length}

The bound depends strongly on the prescribed minimum weight.
Table~\ref{tab:code-fixed-length} shows this for the length $48$.
\begin{table}[htbp]
\centering
\small
\begin{tabular}{rrrrl}
\toprule
$n$&$k$&$d$&$\lfloor B_{48,d}\rfloor$&attained by\\
\midrule
48&1&4&276&$d_{48}$ and $d_{48}^{+}$\\
48&2&8&1\,518&$G_{24}\oplus G_{24}$\\
48&3&12&17\,296&$QR_{48}$\\
48&4&16&8\,232&not known\\
\bottomrule
\end{tabular}
\caption{Doubly even codes of length $48$: the bound of
Lemma~\ref{lem:code-lp} for different minimum weights. For $d=16$ the
optimal value is $B_{48,16}=107019/13$; we do not know whether the
bound $8232$ is attained.}
\label{tab:code-fixed-length}
\end{table}

Here
\[
 \begin{split}
 d_{2r}&=\{(x_1,x_1,\ldots,x_r,x_r):
                  x_i\in\mathbb F_2,\ \sum_i x_i=0\},\\
 d_{2r}^{+}&=\langle d_{2r},(1,0,1,0,\ldots,1,0)\rangle
                    \qquad(r\equiv0\pmod4).
 \end{split}
\]
For $r>4$ the code $d_{2r}$ has dimension $r-1$, minimum weight $4$
and $\binom r2$ words of weight $4$. The words of
$d_{2r}^{+}\setminus d_{2r}$ have weight $r$, so that $d_{2r}^{+}$ is
a Type~II code with the same words of weight $4$. Thus the bound for
$d=4$ is attained by the code $d_{48}$, which is not self-dual, and
also by the Type~II code $d_{48}^{+}$. The bound for $d=8$ is attained
by the Type~II code $G_{24}\oplus G_{24}$. Only $d=12$ is the minimum
weight of an extremal Type~II code.

Similarly, for the length $16$ the first-order Reed--Muller code
$\mathrm{RM}(1,4)$, a doubly even code with parameters $[16,5,8]$ and
$A_8=30$, attains the bound $B_{16,8}=30$ for minimum weight $8$,
whereas the bound for minimum weight $4$ is $28$.

As for lattices, $A_d^{\rm ext}$ is in general not an upper bound for
the number of words of minimum weight of all doubly even codes of
length $n$ and minimum weight $d$. For example,
\begin{align*}
 G_{24}\oplus\langle\one_8\rangle:\quad&
 [32,13,8],\qquad A_8=760>620,\\
 G_{24}\oplus{\rm RM}(1,4):\quad&
 [40,17,8],\qquad A_8=789>285.
\end{align*}
Both codes are doubly even and not self-dual. Here $\one_8$ denotes
the all-ones word of length $8$, and the numbers $A_8$ follow from the
weight enumerators $1+y^8$ of $\langle\one_8\rangle$ and
$1+30y^8+y^{16}$ of $\mathrm{RM}(1,4)$. These codes correspond to the
lattices of Section~\ref{sec:lattice-examples} and to the VOAs
$V^\natural\otimes V_{\sqrt2E_8}^{+}$ and
$V^\natural\otimes V_{BW_{16}}^{+}$ of Section~\ref{sec:characters}.

\subsection{Designs and the equality case}

By the Assmus--Mattson theorem \cite{AssmusMattson}, the words of any
fixed weight of an extremal Type~II code of length $n$ form a
$t$-design with
\begin{equation}\label{eq:code-design-strength}
 t=5,\ 3,\ 1\qquad\text{for }n\equiv0,\ 8,\ 16\pmod{24},
\end{equation}
respectively. In addition, the sums $\sum_{B,D}Q_i(|B\cap D|)$ vanish
for $i=t+2$, but in general not for $i=t+1$; see
\cite[Theorem~7.4 and Proposition~7.5 of the arXiv version]{ElkiesKominers}.
Thus for $n\equiv0\pmod{24}$ the vanishing for $i=7$ does not mean
that the words form a $7$-design.

Suppose now that the set ${\cal B}$ of blocks is a $t$-design with
$N$ blocks, fix a block $B$, and let $a_r$ be the number of blocks
$D\ne B$ with $|B\cap D|=r$. Counting the pairs $(J,D)$ consisting of
a $j$-subset $J$ of $B$ and a block $D$ containing $J$ in two ways
gives
\begin{equation}\label{eq:code-design-moments}
 \binom dj+\sum_{r=0,2,\ldots,d/2}a_r\binom rj
   =N\frac{\binom dj^2}{\binom nj},
       \qquad 0\le j\le t .
\end{equation}
For each triple $(n,d,t)$ in Table~\ref{tab:code-designs}, these
equations uniquely determine both $N$ and the intersection numbers.
\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrl}
\toprule
$n$&$d$&$t$&$N$&$(a_0,a_2,\ldots,a_{d/2})$\\
\midrule
8&4&3&14&$(1,12)$\\
24&8&5&759&$(30,448,280)$\\
48&12&5&17\,296&$(630,8316,7425,924)$\\
72&16&5&249\,849&$(5082,84480,123480,34496,2310)$\\
\bottomrule
\end{tabular}
\caption{The solutions of the equations
\eqref{eq:code-design-moments} for $t$-designs with block
intersections in $\{0,2,\ldots,d/2\}$. For $n=72$ no such design is
known.}
\label{tab:code-designs}
\end{table}

In the first three rows $N$ equals the bound of Table~\ref{tab:codes}.
For $n=72$ the equations give $N=A_{16}^{\rm ext}=249849$, whereas the
bound is $455632$. For comparison, the general lower bound
$N\ge\frac nd\binom{n-1}{s}$ for the number of blocks of a
$(2s+1)$-design with block size $d\le n/2$ gives only $N\ge4324$ for
$(n,d)=(48,12)$ and $s=2$; to obtain $17296$ one has to use the
restriction \eqref{eq:code-overlaps} on the intersections.

\begin{proposition}\label{prop:code48}
Let $C$ be a doubly even binary linear code of length $48$ and minimum
weight $12$. Then $A_{12}\le17296$, and equality holds if and only if
$C$ is an extremal Type~II code. By \cite{HLTP}, this is the case if
and only if $C$ is equivalent to the extended quadratic residue code
$QR_{48}$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:code-lp} gives the upper bound, and the positive
degree-one through degree-five coefficients of the certificate
\eqref{eq:code48dual} make an equality shell a $5$-design.
We use its moments to show directly that $C$ is self-dual.

Every doubly even code of length divisible by eight extends to a
Type II code: add $\one$ if necessary and extend a totally singular
subspace in the split quadratic space
$\one^\perp/\langle\one\rangle$, with quadratic form
$q(x)=\operatorname{wt}(x)/2\bmod2$.
Choose such an extension $E\supseteq C$. If $E/C$ has a nonzero
coset, choose a word $v$ of least weight in that coset and put
$w=\operatorname{wt}(v)$. Thus $w$ is a positive multiple of four.
For every minimum word $b\in C$, minimality gives
\[
 w\le\operatorname{wt}(v+b)
   =w+12-2|\operatorname{supp}(v)\cap\operatorname{supp}(b)|.
\]
Self-orthogonality of $E$ makes the intersection even, so it lies
in $\{0,2,4,6\}$. Consequently the polynomial
$f(i)=i(i-2)(i-4)(i-6)$ vanishes on every such intersection.
The design moments give
\begin{align*}
 0&=\frac1{|\mathcal B|}\sum_{B\in\mathcal B}
    f\bigl(|B\cap\operatorname{supp}(v)|\bigr)\\
  &=\frac{w}{4324}
       \bigl(11w^3-396w^2+4906w-20736\bigr).
\end{align*}
Since $w>0$, the cubic factor would have to vanish. But it is
congruent to $-1$ modulo $11$ for every integer $w$.
This contradiction gives $E=C$, so $C$ is extremal Type II.
The converse follows from the extremal enumerator.
\end{proof}

\begin{remark}\label{rem:code48}
The implication from the $5$-design condition to self-duality is
also a case of Lalaude-Labayle's theorem \cite{LalaudeLabayle}; see
\cite[Theorem~1.2(ii)]{HaradaDesign26}. Harada, Munemasa and Tonchev
\cite{HMT} proved uniqueness, up to isomorphism, of the
self-orthogonal $5$-$(48,12,8)$ design.
The proof above gives a direct shortest-coset argument for self-duality;
the uniqueness of the extremal Type~II code is the theorem
of \cite{HLTP}.
\end{remark}

As for lattices, equality does not imply self-duality for all
lengths. The code $d_{16}$ has parameters $[16,7,4]$ and $A_4=28$; it
attains the bound for $(n,d)=(16,4)$ and is not self-dual. In this
case equality implies that the sums $\sum_{B,D}Q_i(|B\cap D|)$ vanish
for $i=1$ and $i=3$ (see Appendix~\ref{app:code-lp}), so that the
blocks form a $1$-design, but they need not form a $2$-design, and
for $d_{16}$ they do not: a $2$-design would require
$\lambda_2=28\binom42/\binom{16}2=7/5$. This is analogous to the
lattice $D_{16}$.

\subsection{A stronger design condition for length 120}

For the lengths $72$, $96$ and $120$ the value of $t$ in
\eqref{eq:code-design-strength} is $5$; as for VOAs and lattices, it
does not grow with $k$. The words of minimum weight of an extremal
Type~II code of length $120$ would form a $5$-$(120,24,8855)$ design
with $N=39\,703\,755$ blocks. If they formed a $7$-design, its
parameters would be $7$-$(120,24,231)$, since
\[
 N\frac{\binom{24}{5}}{\binom{120}{5}}=8855,\qquad
 N\frac{\binom{24}{7}}{\binom{120}{7}}=231.
\]
Harada \cite[Proposition~6.3]{HaradaDesign26} has shown that a
self-orthogonal $7$-$(120,24,231)$ design does not exist. Hence the
words of minimum weight of such a code cannot form a $7$-design. This
does not decide the existence of an extremal $[120,60,24]$ code; the
situation is the same as for the conformal $12$-design condition for
$c=96$ in Section~\ref{sec:c72-120}.

\section{Comparing the three settings}\label{sec:dictionary}

In all three settings there is a prescribed minimum, a set or a space
of minimal elements, and a family of positivity conditions which
bounds its size. The following table lists the corresponding notions;
$n$ denotes the rank of a lattice or the length of a code.
\begin{center}
\small
\begin{tabular}{lccc}
\toprule
&unitary VOA&even lattice&doubly even code\\
\midrule
parameter&$c$&$n$&$n$\\
minimum&first primary weight $k$&minimum $2k$&minimum weight $4k$\\
quantity bounded&$\dim P_k$&$|\operatorname{Min}(L)|$&$A_{4k}$\\
self-dual objects&self-dual VOAs&unimodular lattices&Type~II codes\\
generating series&character&theta series&weight enumerator\\
positivity&Casimir vectors&Gegenbauer polynomials&Johnson scheme\\
designs&conformal&spherical&combinatorial\\
\bottomrule
\end{tabular}
\end{center}
For self-dual objects, $c$ and $n$ are multiples of $8$, and $k$ is
at most $\lfloor n/24\rfloor+1$ in all three cases (with $c$ in place
of $n$ for VOAs). This reflects the structure of the rings of modular
forms and of polynomial invariants to which the characters, theta
series and weight enumerators belong. The standard constructions
leading from codes to lattices and from lattices or codes to VOAs
do not in general preserve the prescribed minimum. They therefore
do not identify the three kissing-number problems.

Construction~A associates with a binary code $C$ of length $n$ the
lattice
\[
 L_A(C)=\frac1{\sqrt2}
     \{z\in\mathbb Z^n:z\bmod2\in C\}.
\]
If $C$ is doubly even with minimum weight $d$, then $L_A(C)$ is even,
and
\[
 \det L_A(C)=2^{\,n-2\dim C},\qquad
 \min L_A(C)=\min(2,d/2)=2,\qquad
 |\operatorname{Min}(L_A(C))|=2n+16A_4(C);
\]
moreover, $L_A(C)$ is unimodular if and only if $C$ is self-dual.
Because of the vectors $\pm\sqrt2e_i$ the minimum is $2$ for every
$d$. For $C=H_8$ one obtains the lattice $E_8$ with its $240$ roots,
but for $C=G_{24}$ one obtains a lattice with $48$ roots, namely the
Niemeier lattice with root system $24A_1$, and not the Leech lattice.

Similarly, the lattice VOA $V_L$ of an even lattice $L$ of rank $n$
has central charge $n$ and
$\dim(V_L)_1=n+|\{x\in L:(x,x)=2\}|\ge n$, so that its first primary
weight is always one. For an extremal even unimodular lattice $L$ of
rank $48$ or $72$, the $\mathbb Z_2$-orbifold of $V_L$ has vanishing
weight-one space, but its weight-two space contains the vectors
$h(-1)h'(-1)\one$; its first primary weight is therefore two, and not
$3$ or $4$. Finally, the code VOA $M_C$ of a doubly even code $C$ of
length $n$, built from $n$ copies of the Virasoro VOA of central
charge $\frac12$, has central charge $n/2$ and
\[
 \dim(M_C)_2=n+A_4(C),\qquad
 \dim P_2(M_C)=n-1+A_4(C),
\]
because the $n$ Virasoro vectors of central charge $\frac12$ have
weight two. Thus none of these constructions identifies the numbers
$A_{4k}$, $|\operatorname{Min}(L)|$ and $\dim P_k$ with each other.

\section{Conclusions}\label{sec:scope}

For central charge $24$, the positivity of the invariant form gives
the bound $\dim V_2\le196884$ for unitary VOAs with $V_1=0$ and shows
that, for $\dim V_2>1$, equality is equivalent to the conformal
$6$-design property of $V_2$. By Proposition~\ref{prop:ordinary}, a VOA
attaining the bound has the character $J$ and no irreducible ordinary
module other than itself. If it is $C_2$-cofinite, it is isomorphic to
$V^\natural$ by the uniqueness theorem of \cite{DJJR}.

For first primary vectors of weight $k$, the bound obtained equals the
number $p_k^{\rm ext}$ given by the formal extremal character, for all
unitary VOAs of CFT type with $P_h=0$ for $1\le h<k$, in the cases
\[
 (k,c)=(1,8),\ (1,16),\ (2,24),\ (3,48),\ (3,56).
\]
In the cases
\[
 (2,32),\ (2,40),\ (4,72),\ (4,80),\ (5,96),\ (6,120)
\]
it equals $p_k^{\rm ext}$ under the additional hypotheses of
Table~\ref{tab:voa}, which are satisfied by extremal VOAs; for $c=32$
and $c=40$ these hypotheses cannot be omitted. For $c=64$ the bound
\eqref{eq:c64-weaker} is larger than $p_3^{\rm ext}$, and the maximum
of $\dim P_3$ is not determined.

For even lattices and doubly even codes of the extremal minimum, the
optimal two-point linear-programming bounds equal the numbers of
minimal vectors or words of extremal self-dual objects exactly for the
ranks or lengths $8$, $16$, $24$ and $48$, among the multiples of $8$
up to $120$. These bounds are optimal for the linear programmes
considered. Improvements would have to use further information, such
as the lattice or code structure, or conditions on triples of points.

An object attaining one of these bounds need not be self-dual, as the
lattice $D_{16}$, the code $d_{16}$ and the VOA $V_{D_{16}}$ show. For
rank and length $48$ equality does imply self-duality, and the same
holds for $C_2$-cofinite VOAs of central charge $24$ by the result of
\cite{DJJR}. For central charge $48$ we do not know whether a unitary
VOA with $V_1=0$, $V_2=\mathbb C\omega$ and $\dim V_3=42\,987\,520$
exists. The computations for $c=120$ give no information about the
existence of an extremal VOA.

\appendix
\section{The certificates for vertex operator algebras and the programs}\label{app:certificates}

Table~\ref{tab:voa-certificates} lists the linear combinations of the
identities \eqref{eq:reduced-row} which give the certificates used in
Proposition~\ref{prop:voa-table}. In each row the multipliers refer to
the identities with $n=2k+2,2k+4,\ldots,D$, in this order. The
resulting identity has the form \eqref{eq:normalized-certificate} with
$M=p_k^{\rm ext}$, where the coefficients $\mu_h$ are nonnegative
except for those of the defects which are assumed to vanish according
to the fourth column.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{rrrcl}
\toprule
$k$&$c$&$D$&assumption&multipliers\\
\midrule
1&8&4&---&$1$\\
1&16&6&---&$-35,\ 12$\\
2&24&6&---&$1/4$\\
2&32&6&$a_2=0$&$1/4$\\
2&40&6&$a_2=0$&$1/4$\\
3&48&10&---&$-2732519576/2131017741,\ 278179336/2131017741$\\
3&56&10&---&$-3332/2277,\ 112/759$\\
4&72&10&$a_6=0$&$9/164$\\
4&80&10&$a_6=0$&$1/18$\\
5&96&14&$a_6=0$&$-2016032/5430675,\ 32128/1810225$\\
6&120&14&$a_6=a_{10}=0$&$311/17028$\\
\bottomrule
\end{tabular}
\caption{The certificates for the entries U and C of
Table~\ref{tab:voa}.}
\label{tab:voa-certificates}
\end{table}

For $k=4$ the certificates are
\begin{align*}
 c=72:\quad p={}&\frac{p^2}{2593096792}
 +\frac{960771829}{184698132465888}a_4
 -\frac{20919}{124818760}a_6
 +\frac{18}{11111}a_8+\frac9{164}a_{10},\\
 c=80:\quad p={}&\frac{p^2}{173492850}
 +\frac{4577645}{393672714084}a_4
 -\frac{197}{937260}a_6+\frac1{18}a_{10}.
\end{align*}
In both cases the coefficient of $a_6$ is negative. The same holds for
$c=96$: without the assumption $a_6=0$, the identity displayed in
Section~\ref{sec:c72-120} contains the additional term
$-31210245608\,a_6/82784585896827045$. Together with the identities
given in Sections~\ref{sec:characters} and~\ref{sec:higher-cases},
these are the eleven certificates of Table~\ref{tab:voa-certificates}.
The identity \eqref{eq:c64-weaker} for $c=64$ is not included in the
table.

The source file of this paper contains three Python programs after
\verb|\end{document}|, where they are ignored by \LaTeX. They require
Python~3.9 or later and SymPy (they were run with version 1.14.0), and
they use no linear-programming software and no external data. They can
be extracted and run with the following commands, in which
\texttt{paper.tex} stands for the name of the source file:
\begin{verbatim}
awk '/^%% BEGIN VOA_VERIFIER$/{p=1;next}
     /^%% END VOA_VERIFIER$/{p=0} p' \
  paper.tex > voa_verify.py
awk '/^%% BEGIN LATTICE_VERIFIER$/{p=1;next}
     /^%% END LATTICE_VERIFIER$/{p=0} p' \
  paper.tex > lattice_verify.py
awk '/^%% BEGIN CODE_VERIFIER$/{p=1;next}
     /^%% END CODE_VERIFIER$/{p=0} p' \
  paper.tex > code_verify.py
python3 voa_verify.py
python3 lattice_verify.py
python3 code_verify.py
\end{verbatim}
The first program computes the Gram matrices of the Virasoro algebra
from its commutation relations, forms the identities
\eqref{eq:reduced-row}, and verifies the eleven certificates and the
identity \eqref{eq:c64-weaker}. It also computes the formal extremal
characters of Table~\ref{tab:voa} and verifies
\eqref{eq:c24-indicial}, \eqref{eq:c24-first-recurrence} and the
reduced recurrence in the proof of
Proposition~\ref{prop:ordinary}. It also checks the symbolic
weight-one identity and the base-row determinants.

The second program verifies the bounds of Table~\ref{tab:lattices} and
their optimality by the method of Appendix~\ref{app:lp-optimality}, as
well as the numbers $K_n^{\rm ext}$. The third program verifies the
bounds of Tables~\ref{tab:codes} and~\ref{tab:code-fixed-length} and
their optimality, the formal extremal weight enumerators, and the
computations with the equations \eqref{eq:code-design-moments}
described in Appendix~\ref{app:code-lp}.

\section{Optimality of the linear-programming bounds for lattices}
\label{app:lp-optimality}

We show that the numbers $B_{n,k}$ of Table~\ref{tab:lattices} cannot
be improved by any polynomial satisfying the hypotheses of
Lemma~\ref{lem:lattice-lp}. For each row of the table, the program
gives a polynomial $h$ with integral coefficients such that
$f=g_k(t)h(t^2)$ satisfies these hypotheses, and nonnegative rational
numbers $A_0,\ldots,A_k$ such that
\begin{equation}\label{eq:primal-masses}
 B=2+\sum_{j=0}^k A_j=\frac{2f(1)}{f_0},\qquad
 2+\sum_{j=0}^k A_jQ_{2s}^{(n)}\!\left(\frac{j}{2k}\right)\ge0
 \quad(s\ge1).
\end{equation}
The number $A_j$ plays the role of the number of points of $X$ whose
inner product with a fixed point of $X$ is $\pm j/(2k)$; the
contributions $2$ belong to the point itself and to its antipode. The
numbers $A_j$ need not be integers, and they need not come from a
lattice.

The infinitely many inequalities in \eqref{eq:primal-masses} can be
verified by a finite computation, because the Gegenbauer polynomials
of high degree are uniformly small on $[-\frac12,\frac12]$. Indeed, by
Laplace's integral representation,
\[
 Q_m^{(n)}(t)=
 \mathbb E\left[\bigl(t+i\sqrt{1-t^2}\,U\bigr)^m\right],
\]
where $U$ is the first coordinate of a random point which is uniformly
distributed on $S^{n-2}$. Since
$|t+i\sqrt{1-t^2}\,U|^2\le\frac14+\frac34U^2\le1$ for
$|t|\le\frac12$, we obtain for $|t|\le\frac12$ and $m\ge2D$
\[
 |Q_m^{(n)}(t)|
 \le\mathbb E(1/4+3U^2/4)^D
 =M_D(n):=\sum_{j=0}^D
   \binom Dj\left(\frac14\right)^{D-j}
   \left(\frac34\right)^j
   \frac{(1/2)_j}{((n-1)/2)_j}.
\]
We take $D=20$ for $n\le88$, $D=24$ for $n=96,104,112$, and $D=28$ for
$n=120$. The program verifies the inequalities in
\eqref{eq:primal-masses} for $2s\le2D$ exactly, and it verifies that
$(B-2)M_D(n)<2$; in fact $(B-2)M_D(n)<\frac43$ in all cases. For
$2s>2D$ we then have
$\bigl|\sum_jA_jQ_{2s}^{(n)}(j/(2k))\bigr|\le(B-2)M_D(n)<2$, which
proves the remaining inequalities.

Let now $F=\sum_sF_{2s}Q_{2s}^{(n)}$ be any even polynomial satisfying
the hypotheses of Lemma~\ref{lem:lattice-lp}. Then, by
\eqref{eq:primal-masses},
\[
\begin{split}
 2F(1)+\sum_jA_jF\!\left(\frac{j}{2k}\right)
 &=BF_0+\sum_{s\ge1}F_{2s}
 \left(2+\sum_jA_jQ_{2s}^{(n)}\!\left(\frac{j}{2k}\right)\right)\\
 &\ge BF_0.
\end{split}
\]
Since $F(j/(2k))\le0$ for $0\le j\le k$, the left-hand side is at most
$2F(1)$. Hence $2F(1)/F_0\ge B$. Thus the rational number $B=B_{n,k}$
is the optimal value. The passage to the even integer
$2\lfloor B/2\rfloor$ uses in addition that the number of minimal
vectors of a lattice is an even integer.

For $n\le56$ and $n=72$ the polynomials $h$ are, with $x=t^2$,
\[
\begin{array}{c|l}
n&h(x)\\ \hline
8&1\\
16&8x-3\\
24&1\\
32&1144x^2-606x+55\\
40&8624x^2-4235x+384\\
48&6x+1\\
56&66742080x^3-38971912x^2+5832568x-201313\\
72&6848868x^2-322027x-8061 .
\end{array}
\]
The remaining polynomials and all the numbers $A_j$ are contained in
the program. The program also computes the numbers $K_n^{\rm ext}$,
using the basis $E_4^{\,n/8-3j}E_6^{\,2j}$ of the space of modular
forms of weight $n/2$.

\section{The linear-programming bounds for codes}\label{app:code-lp}

Let $d\le n/2$. For $0\le s\le d$ put $j=d-s$ and
$v_j=\binom dj\binom{n-d}{j}$; this is the number of $d$-subsets of an
$n$-set which meet a given $d$-subset in exactly $s$ elements. The
zonal functions used in Section~\ref{sec:codes} are
\begin{equation}\label{eq:johnson-zonal}
 Q_i(s)=\frac1{v_j}\sum_{a=0}^{j}
       (-1)^{j-a}\binom{d-a}{j-a}
          \binom{d-i}{a}\binom{n-d+a-i}{a},
 \qquad 0\le i\le d ,
\end{equation}
where a binomial coefficient is zero if its lower entry is negative or
larger than its upper entry. Thus $Q_0=1$ and $Q_i(d)=1$. These
functions satisfy the orthogonality relations
\[
 \sum_{j=0}^d v_jQ_i(d-j)Q_\ell(d-j)
   =\delta_{i\ell}
      \frac{\binom nd}{\binom ni-\binom n{i-1}},
\]
which the program verifies.

For each of the fifteen pairs $(n,d)$ of Table~\ref{tab:codes} and for
the six further pairs $(16,8)$, $(24,4)$, $(24,12)$, $(48,4)$,
$(48,8)$ and $(48,16)$, the program contains a function
$F=1+\sum_ib_iQ_i$ satisfying the hypotheses of
Lemma~\ref{lem:code-lp} and nonnegative rational numbers $\alpha_s$,
$s=0,2,\ldots,d/2$, such that
\[
 1+\sum_s\alpha_sQ_i(s)\ge0\quad(1\le i\le d),
 \qquad
 B=1+\sum_s\alpha_s=1+\sum_i b_i=F(d).
\]
This implies that $F(d)=B_{n,d}$. Indeed, if $G=1+\sum_i c_iQ_i$ is
any function satisfying the hypotheses of the lemma, then
\[
 G(d)+\sum_s\alpha_sG(s)
   =B+\sum_i c_i\left(1+\sum_s\alpha_sQ_i(s)\right)\ge B,
\]
and the left-hand side is at most $G(d)$, because $G(s)\le0$ for
$s=0,2,\ldots,d/2$. Hence $G(d)\ge B$. Since the Johnson scheme has
only $d+1$ zonal functions, no estimate for functions of high degree
is needed here. As in the case of lattices, the numbers $\alpha_s$
need not be integers.

\paragraph{Length $48$ and minimum weight $12$.}
The sharp length-$48$, minimum-$12$ case also illustrates how the
certificate determines the equality conditions. One may take
\begin{align}\label{eq:code48dual}
 F(s)&=\frac{1081}{4320}s^2(s-2)(s-4)(s-6)\notag\\
 &=1+\frac{6157}{516}Q_1(s)
       +\frac{6960}{43}Q_2(s)
       +\frac{892483}{492}Q_3(s)\notag\\
 &\qquad+\frac{606441}{86}Q_4(s)
       +\frac{14554584}{1763}Q_5(s).
\end{align}
It has $F(12)=17296$ and vanishes at $s=0,2,4,6$.
The matching masses are
\[
 (\alpha_0,\alpha_2,\alpha_4,\alpha_6)=(630,8316,7425,924).
\]
At equality, all five positive coefficients force the harmonic
sums in degrees $1$ through $5$ to vanish. Thus the shell is a
$5$-design, proving the equality step used in
Proposition~\ref{prop:code48}.
The fixed-block equations \eqref{eq:code-design-moments} also force
the displayed intersection counts for every block. Substituting
these counts into the degree-$7$ zonal moment gives zero, whereas
the degree-$6$ moment is positive. Thus the blocks are not a
$6$-design. This also follows from the necessary incidence number
\[
 \lambda_6=17296\,\frac{\binom{12}{6}}{\binom{48}{6}}
           =\frac{56}{43},
\]
which is not an integer.

For the other three matching rows, short normalized duals are
\[
 \begin{array}{c|l}
 (n,d)&F\\ \hline
 (8,4)&1+7Q_1+6Q_2\\[7pt]
 (16,4)&1+\dfrac{21}{13}Q_1+\dfrac{330}{13}Q_3\\[9pt]
 (24,8)&1+\dfrac{4094}{1683}Q_1+\dfrac{35}{11}Q_2
                  +\dfrac{115115}{153}Q_7 .
 \end{array}
\]
The corresponding masses are $(1,12)$, $(15,12)$, and
$(30,448,280)$.  Equality yields design strength $3$, $1$, and $5$,
respectively, with the additional vanishing degrees described in the
text.  These examples distinguish the largest active polynomial degree
from the design strength, which requires vanishing in every degree
up to that strength.

To compare the LP bounds with the formal weight enumerators, the same
program independently constructs \eqref{eq:gleason} by triangular
elimination in $z=y^4$ and verifies every coefficient of the fifteen
enumerators. It also solves the systems
\eqref{eq:code-design-moments} exactly and checks the quartic moment
used in the shortest-coset argument of Proposition~\ref{prop:code48}.
All these calculations use rational arithmetic and require no LP solver.

\end{document}